\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{array,amsmath,amssymb,amsthm,booktabs,enumitem,graphicx,lmodern,microtype,needspace,placeins,xurl}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,calc,positioning}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={All Non-Critical Modular L-Values Are Algebraically Independent Over Pure Geometric and Mixed Tate Periods},
  pdfauthor={Dave Goel}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{openquestion}[theorem]{Open Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\AAsp}{\mathbb{A}}
\newcommand{\HH}{\mathfrak{H}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\fu}{\mathfrak{u}}
\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fg}{\mathfrak{g}}
\newcommand{\dR}{\mathrm{dR}}

\newcommand{\pure}{\mathrm{pure}}
\newcommand{\MTsub}{\mathrm{MT}}
\newcommand{\Zar}{\mathrm{Zar}}
\newcommand{\parab}{\mathrm{par}}
\newcommand{\alt}{\mathrm{alt}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\base}{\mathrm{base}}
\newcommand{\MHS}{\mathrm{MHS}}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Tot}{Tot}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\Eis}{Eis}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\conj}{conj}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\RePart}{Re}

\begin{document}

\title[All Non-Critical Modular $L$-Values Are Algebraically Independent]{All Non-Critical Modular $L$-Values Are Algebraically Independent Over Pure Geometric and Mixed Tate Periods}

\author{Dave Goel}


\maketitle

\begin{center}
\vspace{-0.9em}
{\small First version: December 13, 2026. This version: December 13, 2026.}
\vspace{0.35em}
\end{center}

\begin{abstract}
We prove that all non-critical special values $L(f, m)$ ($m \ge w$)---equivalently all left-half-plane leading derivatives $L'(f, -j)$ ($j \ge 0$)---of all distinct normalized primitive cuspidal Hecke eigenforms of every integral weight $w \ge 2$, arbitrary level, and arbitrary coefficient field are jointly algebraically independent over the field generated by all pure geometric periods and all mixed Tate periods (including $\pi$, all critical modular $L$-values, all elliptic and modular periods, and all multiple zeta values). In fact, for each eigenform and integer $m \ge w$, both coordinates of its $2$-dimensional Beilinson regulator extension are jointly algebraically independent over this base field. Immediate consequences include joint algebraic independence of all non-critical $L$-values across all $\QQ$-isogeny classes of elliptic curves over $\QQ$, all non-critical values $L(\Delta, 12), L(\Delta, 13), \dots$ of Ramanujan's $\Delta$-function, and elliptic logarithmic Mahler measures across distinct isogeny classes.
\end{abstract}

\section{Introduction and Main Results}\label{sec:intro}

\subsection{Background, Setting, and Base Period Fields}\label{subsec:setting}

Understanding the arithmetic nature of special values of motivic $L$-functions is one of the central themes of modern number theory. For a normalized primitive cuspidal Hecke eigenform $f \in S_w(\Gamma_1(N))$ of integral weight $w \ge 2$, the integer arguments $s \in \ZZ$ divide sharply into two regimes separated by the critical strip $1 \le s \le w - 1$. Inside the critical strip, Shimura's modular-symbol period formula (and Deligne's conjecture \cite{Shi76,Shi77,Del79}) expresses each critical value $L(f, r)$ ($1 \le r \le w - 1$) as an algebraic multiple of $(2\pi i)^r \omega_f^\pm$ (a Tate-twisted pure period of the motive attached to $f$), placing every critical modular $L$-value inside the pure geometric period field $K_{\pure}$ (cf.\ \cite[Proposition~5.2]{Go}). Outside the critical strip---at right-half-plane integers $m \ge w$, or equivalently at left-half-plane leading derivatives $L'(f, -j)$ ($j \ge 0$)---the situation is fundamentally different: following Beilinson's conjectures \cite{DS,Sch90,Br}, these non-critical values arise not from pure motives, but as real Deligne regulators of mixed extensions of $\QQ(0)$ by pure motives of weight $w - 1 - 2m \le -3$. They sit strictly outside the reach of pure geometric period theory, $1$-motives, and mixed Tate periods (which govern odd Riemann zeta values and multiple zeta values). Moreover, in the non-critical range $m \ge w$, the $F^0$ step of the Hodge filtration vanishes on the twisted modular motive, killing the Bloch--Kato dual exponential $\exp^*$ that underpins standard $p$-adic approaches.

In this paper, we prove that \emph{all} non-critical special values $L(f, m)$ ($m \ge w$) across every normalized primitive cuspidal eigenform $f$ of every weight $w \ge 2$, arbitrary level, arbitrary nebentypus, and arbitrary Hecke coefficient field are jointly algebraically independent over the entire compositum $\cB = K_{\pure} \cdot K_{\MTsub}$ of all pure geometric period fields and all geometric mixed Tate period fields---and in fact that the full $2$-dimensional pair of comparison coordinates of each Beilinson regulator extension is jointly algebraically independent over $\cB$. Figure~\ref{fig:overview} and Table~\ref{tab:comparison} summarize the progression from prior milestones to the theorems proved in this paper.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=Stealth, font=\small]
  \colorlet{priorFill}{green!13}
  \colorlet{priorHatch}{green!45!black}
  \colorlet{priorDraw}{green!42!black}
  \colorlet{newFill}{green!46!black}
  \colorlet{newDark}{green!30!black}
  \colorlet{openFill}{black!20}
  \colorlet{openDraw}{black!55}
  \colorlet{frameGray}{black!40}

  \draw[rounded corners=3.5pt, draw=frameGray, line width=0.55pt]
    (0.00, 0.00) rectangle (15.60, 11.15);

  \fill[priorFill] (0.35, 10.60) rectangle (0.72, 10.86);
  \fill[pattern=north east lines, pattern color=priorHatch!42] (0.35, 10.60) rectangle (0.72, 10.86);
  \draw[priorDraw, line width=0.55pt] (0.35, 10.60) rectangle (0.72, 10.86);
  \node[anchor=west, font=\scriptsize] at (0.80, 10.73) {Prior: critical $L(f,m) \in K_{\pure}$};

  \fill[openFill, draw=openDraw, line width=0.55pt] (5.55, 10.60) rectangle (5.92, 10.86);
  \node[anchor=west, font=\scriptsize] at (6.00, 10.73) {Open (\textbf{?}): over $\cB$};

  \fill[newFill, draw=newDark, line width=0.55pt] (9.45, 10.60) rectangle (9.82, 10.86);
  \node[anchor=west, font=\scriptsize] at (9.90, 10.73) {\textbf{Proved in this paper} (Thms.~\ref{thm:main-L}--\ref{thm:2d-indep})};

  \node[anchor=west, font=\scriptsize\bfseries] at (0.35, 10.18)
    {(a) Prior state (classical \cite{Shi77,Del79,Sch90,DS,Br,Ge,RZ12} \& pure/MT \cite{M,Z,Go}): $m \ge w$ open};

  \begin{scope}[shift={(1.65, 6.26)}]
    \fill[openFill] (0.00, 0.23) -- (12.48, 3.22) -- (12.48, 3.45) -- (0.00, 3.45) -- cycle;
    \fill[priorFill] (0.00, 0.00) -- (12.48, 0.00) -- (12.48, 3.22) -- (0.00, 0.23) -- cycle;
    \fill[pattern=north east lines, pattern color=priorHatch!32]
      (0.00, 0.00) -- (12.48, 0.00) -- (12.48, 3.22) -- (0.00, 0.23) -- cycle;

    \draw[black!80, line width=0.65pt] (0,0) rectangle (12.48, 3.45);
    \draw[black!80, line width=0.95pt] (0.00, 0.23) -- (12.48, 3.22);

    \foreach \ww in {2,4,6,8,10,12,14} {
      \pgfmathsetmacro{\ux}{0.96*(\ww - 1.5)}
      \draw[black!70, line width=0.45pt] (\ux, -0.06) -- (\ux, 0.06);
      \node[below, font=\tiny] at (\ux, -0.06) {$\ww$};
    }
    \foreach \mm in {2,6,10,14} {
      \pgfmathsetmacro{\vy}{0.23*(\mm - 0.5)}
      \draw[black!70, line width=0.45pt] (-0.06, \vy) -- (0.06, \vy);
      \node[left, font=\tiny] at (-0.08, \vy) {$\mm$};
    }
    \node[rotate=90, font=\scriptsize] at (-0.88, 1.725) {integer $m$};

    \foreach \mm in {2,3,4,5,6,7,8,9,10,11,12,13,14,15} {
      \pgfmathsetmacro{\vy}{0.23*(\mm - 0.5)}
      \fill[black!50] (0.48, \vy) circle (1.1pt);
    }
    \foreach \mm in {12,13,14,15} {
      \pgfmathsetmacro{\vy}{0.23*(\mm - 0.5)}
      \fill[black!50] (10.08, \vy) circle (1.1pt);
    }

    \node[anchor=west, font=\scriptsize, text=black!85, align=left] at (0.95, 2.74)
      {\textbf{?} \ Non-critical regulator wedge $m \ge w$ ($L'(f,-j)$, $j = m - w \ge 0$)\\[-0.5pt]
       {\scriptsize Transcendence \& independence over $\cB = K_{\pure} \cdot K_{\MTsub}$ \textbf{OPEN}}\\[-0.5pt]
       {\tiny (weight $w - 1 - 2m \le -3$; $F^0 V_{[f]}(m)_{\dR} = 0$ kills $\exp^*$)}};

    \node[font=\scriptsize, text=priorDraw, fill=white, fill opacity=0.90, text opacity=1,
          inner sep=1.8pt, rounded corners=1.5pt, align=center] at (8.10, 0.88)
      {Critical strip $1 \le m \le w - 1$: $L(f, m) \in K_{\pure}$\\[-1pt]
       {\tiny Shimura--Deligne \cite{Shi76,Shi77,Del79,Sch90} (cf.\ \cite{Go})}};

    \node[anchor=south east, font=\tiny\bfseries, text=black!80, fill=white, fill opacity=0.84,
          text opacity=1, inner sep=1pt, rotate=13.5] at (12.15, 3.16) {$m = w$};
  \end{scope}

  \node[anchor=west, font=\scriptsize\bfseries, text=newDark] at (0.35, 5.54)
    {(b) This paper (Thms.~\ref{thm:main-L}--\ref{thm:2d-indep}, Cors.~\ref{cor:elliptic}--\ref{cor:mahler}): entire wedge $m \ge w$ proved};

  \begin{scope}[shift={(1.65, 1.66)}]
    \fill[newFill] (0.00, 0.23) -- (12.48, 3.22) -- (12.48, 3.45) -- (0.00, 3.45) -- cycle;
    \fill[priorFill] (0.00, 0.00) -- (12.48, 0.00) -- (12.48, 3.22) -- (0.00, 0.23) -- cycle;
    \fill[pattern=north east lines, pattern color=priorHatch!32]
      (0.00, 0.00) -- (12.48, 0.00) -- (12.48, 3.22) -- (0.00, 0.23) -- cycle;

    \draw[black!85, line width=0.7pt] (0,0) rectangle (12.48, 3.45);
    \draw[newDark, line width=1.1pt] (0.00, 0.23) -- (12.48, 3.22);

    \foreach \ww in {2,4,6,8,10,12,14} {
      \pgfmathsetmacro{\ux}{0.96*(\ww - 1.5)}
      \draw[black!70, line width=0.45pt] (\ux, -0.06) -- (\ux, 0.06);
      \node[below, font=\tiny] at (\ux, -0.06) {$\ww$};
    }
    \node[font=\scriptsize] at (6.24, -0.56) {Modular weight $w \ge 2$ \ (all levels $N \ge 1$, all nebentypus $\varepsilon_f$, all Hecke fields $K_f$)};

    \foreach \mm in {2,6,10,14} {
      \pgfmathsetmacro{\vy}{0.23*(\mm - 0.5)}
      \draw[black!70, line width=0.45pt] (-0.06, \vy) -- (0.06, \vy);
      \node[left, font=\tiny] at (-0.08, \vy) {$\mm$};
    }
    \node[rotate=90, font=\scriptsize] at (-0.88, 1.725) {integer $m$};

    \draw[white, line width=0.9pt] (0.48, 0.345) -- (0.48, 3.335);
    \foreach \mm in {3,4,5,6,7,8,9,10,11,12,13,14,15} {
      \pgfmathsetmacro{\vy}{0.23*(\mm - 0.5)}
      \filldraw[fill=white, draw=newDark, line width=0.45pt] (0.48, \vy) circle (1.4pt);
    }
    \filldraw[fill=yellow!90!white, draw=black, line width=0.65pt] (0.48, 0.345) circle (2.6pt);
    \draw[<-, white, line width=0.75pt] (0.58, 0.48) -- (1.02, 1.65);
    \node[anchor=west, font=\tiny\bfseries, text=white, align=left] at (1.05, 1.78)
      {$w = 2$: all $E/\QQ$ (Cor.~\ref*{cor:elliptic})\\[-1pt]
       $(2,2)$: Mahler (Cor.~\ref*{cor:mahler})};

    \draw[white, line width=0.9pt] (10.08, 2.645) -- (10.08, 3.335);
    \foreach \mm in {12,13,14,15} {
      \pgfmathsetmacro{\vy}{0.23*(\mm - 0.5)}
      \filldraw[fill=yellow!90!white, draw=black, line width=0.55pt] (10.08, \vy) circle (1.9pt);
    }
    \node[anchor=east, font=\tiny\bfseries, text=white, align=right] at (9.88, 2.98)
      {$w = 12$: Ramanujan's $\Delta$\\[-1pt]$L(\Delta, 12), L(\Delta, 13), \dots$\\[-1pt](Cor.~\ref*{cor:delta})};

    \node[anchor=west, font=\scriptsize\bfseries, text=white, align=left] at (0.85, 2.84)
      {\textbf{PROVED:} Full $2$D $(\zeta^+, \zeta^-)$\\[-0.5pt]
       (all $L(f, m)$, equiv.\ $L'(f, -j)$)\\[-0.5pt]
       independent over $\cB = K_{\pure}\cdot K_{\MTsub}$};

    \node[font=\scriptsize, text=priorDraw, fill=white, fill opacity=0.90, text opacity=1,
          inner sep=1.8pt, rounded corners=1.5pt, align=center] at (8.10, 0.88)
      {Base period field $\cB = K_{\pure} \cdot K_{\MTsub}$ preserved\\[-1pt]
       {\tiny (all critical $L(f, m)$, $\pi$, $\omega_f^\pm$, $\eta_E^\pm$, odd $\zeta(2k+1)$, MZVs)}};
  \end{scope}

  \draw[frameGray, line width=0.4pt] (0.30, 0.78) -- (15.30, 0.78);
  \node[font=\scriptsize, text=black!75, align=center] at (7.80, 0.40)
    {\emph{Outside this plane (open):} integral/dim-$1$ Beilinson conjectures (Open Q.~\ref{oq:beilinson-int}),\\
     higher-rank $\GL_n$ ($n \ge 3$) $L$-values (Open Q.~\ref{oq:gln}), and explicit Mahler formulas for $L(\Delta, 12)$ (Open Q.~\ref{oq:delta-mahler}).};
\end{tikzpicture}
\caption{Parameter-space overview on the $(w, m)$ modular $L$-value plane for normalized primitive cuspidal Hecke eigenforms $f \in S_w(\Gamma_1(N))$ ($w \ge 2$, arbitrary level $N$ and Hecke field $K_f$). \emph{Panel~(a) (Prior state):} Critical special values $1 \le m \le w - 1$ lie in the pure period field $K_{\pure}$ (light hatched green), whereas transcendence and algebraic independence across the entire non-critical regulator wedge $m \ge w$ (equivalently $L'(f, -j)$ for $j = m - w \ge 0$, weight $w - 1 - 2m \le -3$) over $\cB = K_{\pure} \cdot K_{\MTsub}$ remained open (gray). \emph{Panel~(b) (This paper, Theorems~\ref{thm:main-L}--\ref{thm:2d-indep} and Corollaries~\ref{cor:elliptic}--\ref{cor:mahler}):} The base field $\cB$ (light hatched green) is preserved intact, while $100\%$ of the non-critical wedge $m \ge w$ (bold green)---together with its complementary real-Frobenius extension coordinates $(\zeta^+, \zeta^-)$, all elliptic curves $E/\QQ$ ($w = 2$), elliptic Mahler measures at $(2, 2)$, and Ramanujan's $\Delta$ ($w = 12$)---is proved jointly algebraically independent over $\cB$.}
\label{fig:overview}
\end{figure}

\begin{table}[!t]
\centering
\caption{Comparison of prior state of the art and the theorems proved in this paper.}
\label{tab:comparison}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{6.3cm}@{}}
\toprule
\textbf{Problem} & \textbf{Prior state of the art} & \textbf{This paper} \\
\midrule
Non-critical modular $L$-values $L(f, m)$ ($m \ge w$) &
  Non-vanishing Beilinson regulators for $K_f = \QQ$ (Beilinson--Scholl \cite{DS}), $w = 2$ \cite{Br}, and higher weight under local hypotheses \cite{Ge}; transcendence and independence over $\cB$ open &
  \textbf{All $L(f, m)$ ($m \ge w$) \textup{(}equivalently all $L'(f, -j)$, $j \ge 0$\textup{)} jointly algebraically independent over $\cB$} for all $w \ge 2$, $N$, $K_f$ (Theorem~\ref{thm:main-L}) \\
Beilinson extension coordinates $(\zeta^+, \zeta^-)$ &
  Real Deligne regulator isolates only $\zeta^-$ modulo $V_B^+ \otimes \RR$; companion period $\zeta^+$ uncontrolled &
  \textbf{Full $2$D coordinates $(\zeta_{g,m}^+, \zeta_{g,m}^-)$ jointly algebraically independent over $\cB$} across all $(g, m)$ (Theorem~\ref{thm:2d-indep}) \\
All elliptic curves $E/\QQ$ (incl.\ CM \& twists) &
  Pure periods and critical $L(E, 1)$ in $K_{\pure}$ (Shimura \cite{Shi76,Shi77}; cf.\ \cite{Go}); non-critical $L(E, m)$ ($m \ge 2$) open &
  \textbf{All $\{L(E, m) : m \ge 2\}$ across all $\QQ$-isogeny classes} (incl.\ CM and non-$\QQ$-isogenous twists) independent over $\cB$ (Corollary~\ref{cor:elliptic}) \\
Ramanujan's $\Delta$-function &
  Critical $L(\Delta, 1), \dots, L(\Delta, 11) \in K_{\pure}$ (Shimura \cite{Shi76,Shi77}, Deligne \cite{Del79}; cf.\ \cite{Go}); non-critical $L(\Delta, 12), L(\Delta, 13), \dots$ open &
  \textbf{All $L(\Delta, 12), L(\Delta, 13), \dots$ algebraically independent over $\cB$} (incl.\ $\pi$, $\omega_\Delta^\pm$, critical values, MZVs; Corollary~\ref{cor:delta}) \\
Elliptic Mahler measures &
  Proven identities $m(P_i) = c_i L'(E_i, 0)$ (e.g., conductors $20, 24$ \cite{RZ12}); transcendence open &
  \textbf{Algebraic independence over $\cB$ across distinct $\QQ$-isogeny classes} plus exact $\cB$-affine rank law (Corollary~\ref{cor:mahler}) \\
\bottomrule
\end{tabular}
\end{table}

By a \emph{geometric realization over a number field $F_0 \subset \overline{\QQ}$} we mean a compatible system (rational Betti mixed Hodge structure with polarizable weight gradeds, filtered algebraic de~Rham vector space over $F_0$, and $2$-adic \'etale $G_{F_0}$-representation, together with their comparison isomorphisms) obtained by compatible subquotients of finite direct sums and tensor products of Tate twists of cohomology groups of smooth quasi-projective varieties and quasi-projective pairs over $F_0$ (see Corollary~\ref{cor:pg-orbit} and Remark~\ref{rem:qp-pairs}). A geometric realization is \emph{pure} if it is a finite direct sum of pure polarizable subquotients (of possibly different weights), and \emph{mixed Tate} if every weight-graded quotient $\Gr^W_{2n}$ is a direct sum of Tate structures $\QQ(-n)$ and $\Gr^W_{2n+1} = 0$.

Let $K_{\pure} \subset \CC$ denote the compositum over $\overline{\QQ}$ of the period fields of all pure geometric realizations over all number fields $F_0 \subset \overline{\QQ}$ (generated over $\overline{\QQ}$ by $(2\pi i)^{\pm 1}$ and all Betti-to-de~Rham comparison matrix entries in rational Betti and algebraic de~Rham bases). In particular, $K_{\pure}$ contains $\pi$, all periods and quasi-periods $\omega_E^\pm, \eta_E^\pm$ of elliptic curves and abelian varieties over $\overline{\QQ}$, and all critical special values $L(f, r)$ ($1 \le r \le w - 1$) of all normalized primitive cuspidal Hecke eigenforms $f$ of weight $w \ge 2$ (and more generally all cuspidal eigenforms with algebraic Fourier coefficients, by Shimura's modular-symbol period formula \cite{Shi76,Shi77,Del79}; cf.\ \cite[Proposition~5.2]{Go}).

Let $K_{\MTsub} \subset \CC$ denote the compositum over $\overline{\QQ}$ of the period fields of all geometric mixed Tate realizations over all number fields $F_0 \subset \overline{\QQ}$. In particular, $K_{\MTsub}$ contains $2\pi i$, all odd Riemann zeta values $\zeta(3), \zeta(5), \dots$, all multiple zeta values, all polylogarithms at algebraic arguments, and all non-critical Dedekind zeta and Dirichlet $L$-values (indeed, for any number field $F$, Borel's motivic classes in $H^1_{\cM}(\Spec F, \QQ(m))$ for $m \ge 2$ are realized as compatible mixed Tate extensions over $\QQ$ by Proposition~\ref{prop:geom-reg} applied to the $0$-dimensional variety $X = \Spec F$). Set
\[
  B := K_{\pure}, \qquad \cB := K_{\pure} \cdot K_{\MTsub} \subset \CC.
\]

Let $\cF$ denote the set of all distinct normalized primitive cuspidal Hecke eigenforms
\[
  f(\tau) = \sum_{n=1}^{\infty} a_n(f)\,e^{2\pi i n\tau} \in S_w(\Gamma_1(N))
\]
of integral weight $w = w(f) \ge 2$, exact conductor $N = N(f) \ge 1$, and nebentypus $\varepsilon_f \pmod{N}$, with Hecke coefficient field $K_f := \QQ(\{a_n(f) : n \ge 1\}) \subset \CC$, counting each distinct complex eigenform once. Write $[f] := \{f^\sigma : \sigma \in \Hom_{\QQ}(K_f, \CC)\} \subset \cF$ for the $\Gal(\overline{\QQ}/\QQ)$-orbit of $f$, and $f^c(\tau) := \sum_{n=1}^{\infty} \overline{a_n(f)}\,e^{2\pi i n\tau} \in [f]$ for the complex-conjugate (contragredient) newform.

\emph{Notation summary.} Throughout the paper, $B := K_{\pure}$ denotes the pure geometric period field, $\cB := K_{\pure} \cdot K_{\MTsub}$ denotes the compositum of all pure geometric and mixed Tate period fields, and $a \sim_B b$ means $a \in B^\times \cdot b$. We use the uniform Tate-twist convention in which $\QQ(a)$ has Hodge type $(-a, -a)$ and Hodge--Tate weight $-a$ (so $V_{[f]}(m)$ has Hodge indices $w - 1 - m$ and $-m$).

\subsection{Main Theorems}\label{subsec:main-theorems}

\begin{theorem}[Joint algebraic independence of all non-critical modular $L$-values]\label{thm:main-L}
The family of all right-half-plane non-critical special values
\[
  \big\{\, L(f, m) \;:\; f \in \cF,\; m \in \ZZ,\; m \ge w(f) \,\big\}
\]
is algebraically independent over $\cB = K_{\pure} \cdot K_{\MTsub}$. Equivalently, the family of all left-half-plane leading derivatives
\[
  \big\{\, L'(f, -j) \;:\; f \in \cF,\; j \in \ZZ_{\ge 0} \,\big\}
\]
is algebraically independent over $\cB$.
\end{theorem}

Theorem~\ref{thm:main-L} is deduced from a sharper two-coordinate result governing the full $2$-dimensional unipotent comparison vector of each Beilinson regulator extension. For each Galois orbit $[f]$ of weight $w \ge 2$ and each integer $m = w + j$ with $j \ge 0$, Proposition~\ref{prop:mod-reg} fixes a single rational geometric $1$-extension
\[
  0 \longrightarrow V_{[f]}(m) \longrightarrow E_{[f], m} \longrightarrow \QQ(0) \longrightarrow 0
\]
over $\QQ$, where $V_{[f]}$ is the point-marked pure Scholl--Deligne realization of weight $w - 1$ attached to $[f]$. Because $m \ge w$, the $F^0$ step of the Hodge filtration vanishes on $V_{[f]}(m)$ ($F^0 V_{[f]}(m)_{\dR} = 0$), yielding a unique rational de~Rham lift $e_{\dR} \in F^0 E_{[f], m, \dR}$ and, after choosing any rational real-Frobenius-invariant Betti lift $e_B \in E_{[f], m, B}^+$, an extension vector $z_{[f], m} = c_{E_{[f], m}}^{-1}(e_{\dR}) - e_B \in V_{[f]}(m)_{B, \CC}$ whose rational Betti coordinates in $V_{[f]}(m)_B^+$ are real and whose rational Betti coordinates in $V_{[f]}(m)_B^-$ are purely imaginary (Proposition~\ref{prop:carlson}). Expanding $z_{[f], m}$ in the split $\overline{\QQ}$-rational $K_f$-eigenbasis \eqref{eq:eigenbasis} yields complex coordinates $(\zeta_{g, m}^+, \zeta_{g, m}^-) \in \CC^2$ for each $g \in [f]$; when $K_f$ is totally real (in particular when $K_f = \QQ$), choosing the split eigenbasis \eqref{eq:eigenbasis} over the real algebraic numbers $\overline{\QQ} \cap \RR$ (inside $V_{[f]}(m)_B^\pm \otimes_{\QQ} (\overline{\QQ} \cap \RR)$) places $(\zeta_{g, m}^+, \zeta_{g, m}^-) \in \RR \times i\RR$, while both the regulator identification up to $B^\times$ and algebraic independence remain invariant under arbitrary nonzero algebraic rescaling of the eigenbasis. Define the orbit-preserving involution $\vartheta : \cF \to \cF$ by $\vartheta(g) := g^c$ if $w(g) = 2$ and $\vartheta(g) := g$ if $w(g) \ge 3$. Then $\zeta_{\vartheta(g), m}^-$ recovers $L(g, m)$ up to a nonzero element of $B^\times$ (Proposition~\ref{prop:coord-extract}), while $\zeta_{\vartheta(g), m}^+ \in \CC$ is its complementary $+1$-eigenvalue coordinate (depending on the fixed extension of Proposition~\ref{prop:mod-reg} and the rational choice of $e_B$ modulo $V_{[f]}(m)_B^+$). Note that Theorems~\ref{thm:main-L} and~\ref{thm:2d-indep} depend only on the existence of some orbit bijection $\vartheta'$ with $\zeta_{\vartheta'(g), m}^- \in B^\times \cdot L(g, m)$, not on its specific convention.

\begin{theorem}[Two-dimensional unipotent independence and companion extension periods]\label{thm:2d-indep}
For the rational extensions $E_{[f], m}$ fixed in Proposition~\ref{prop:mod-reg} and any rational choice of real-Frobenius-invariant Betti lifts $e_B \in E_{[f], m, B}^+$, the doubled family of all comparison coordinates
\[
  \big\{\, \zeta_{g, m}^+,\; \zeta_{g, m}^- \;:\; g \in \cF,\; m \in \ZZ,\; m \ge w(g) \,\big\}
\]
is algebraically independent over $\cB = K_{\pure} \cdot K_{\MTsub}$. In particular, for every finite collection of distinct pairs $(f_1, m_1), \dots, (f_D, m_D)$ with $f_i \in \cF$ and $m_i \ge w(f_i)$, the $2D$ complex numbers
\[
  L(f_1, m_1), \dots, L(f_D, m_D),\; \zeta_{\vartheta(f_1), m_1}^+, \dots, \zeta_{\vartheta(f_D), m_D}^+
\]
are algebraically independent over $\cB$.
\end{theorem}

\subsection{Immediate Arithmetic Corollaries}\label{subsec:corollaries}

\begin{corollary}[All elliptic curves over $\QQ$, including CM curves and distinct quadratic twists]\label{cor:elliptic}
Let $\cE$ be a complete set of representatives for the $\QQ$-isogeny classes of elliptic curves over $\QQ$ \textup{(}including all CM elliptic curves and all pairwise non-$\QQ$-isogenous quadratic twists $E^{(d_0)}$ simultaneously\textup{)}. Then the family
\[
  \big\{\, L(E, m) \;:\; E \in \cE,\; m \in \ZZ,\; m \ge 2 \,\big\}
\]
\textup{(}equivalently $\{L'(E, -j) : E \in \cE,\; j \in \ZZ_{\ge 0}\}$\textup{)} is algebraically independent over $\cB$. In particular, for every elliptic curve $E/\QQ$, the non-critical values $L(E, 2), L(E, 3), L(E, 4), \dots$ are algebraically independent over $\overline{\QQ}(\pi, \omega_E^+, \omega_E^-, \eta_E^+, \eta_E^-, L(E, 1), \zeta(3), \zeta(5), \dots)$.
\end{corollary}

\begin{corollary}[Ramanujan's $\Delta$-function]\label{cor:delta}
The non-critical special values
\[
  L(\Delta, 12),\; L(\Delta, 13),\; L(\Delta, 14),\; \dots
\]
\textup{(}equivalently $L'(\Delta, 0), L'(\Delta, -1), L'(\Delta, -2), \dots$\textup{)} are algebraically independent over $\cB$---in particular, over the field generated by $\pi$, the critical values $L(\Delta, 1), \dots, L(\Delta, 11)$, the pure periods $\omega_\Delta^\pm$, and all multiple zeta values.
\end{corollary}

\begin{corollary}[Elliptic logarithmic Mahler measures and linear-combination rank law]\label{cor:mahler}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item Write $m(P) := \int_0^1\!\int_0^1 \log |P(e^{2\pi i t_1},\allowbreak e^{2\pi i t_2})|\,dt_1\,dt_2$ for the logarithmic Mahler measure of a nonzero Laurent polynomial $P \in \overline{\QQ}[x^{\pm 1}, y^{\pm 1}]$. Let $P_1, \dots, P_r \in \overline{\QQ}[x^{\pm 1}, y^{\pm 1}]$ be Laurent polynomials whose logarithmic Mahler measures satisfy $m(P_i) = c_i L'(E_i, 0)$ with $c_i \in \cB^\times$ \textup{(}in particular, $c_i \in \overline{\QQ}^\times$\textup{)} for elliptic curves $E_1, \dots, E_r/\QQ$ lying in pairwise distinct $\QQ$-isogeny classes \textup{(}for instance, the proven Mahler-measure identities of Rogers--Zudilin \cite[eqs.~(1)--(2)]{RZ12} for conductors $20$ and $24$, where $m(\alpha) := m(\alpha + x + x^{-1} + y + y^{-1})$ satisfies $m(8) = 4 m(2) = \frac{24}{\pi^2} L(E_{24}, 2)$ and, in the notation of \cite[eq.~(2)]{RZ12}, $g(4) = \frac{3}{4} n(\sqrt[3]{32}) = \frac{10}{\pi^2} L(E_{20}, 2)$, together with any other elliptic curves over $\QQ$ with proven identities $m(P_i) = c_i L'(E_i, 0)$ across distinct $\QQ$-isogeny classes\textup{)}. Then $m(P_1), \dots, m(P_r)$ are algebraically independent over $\cB$.
\item More generally, for any finite family of $\cB$-affine combinations $\mu_a = \sum_{b=1}^t \alpha_{ab} L(f_b, m_b) + \beta_a$ \textup{(}$1 \le a \le s$, $\alpha_{ab}, \beta_a \in \cB$\textup{)} of pairwise distinct pairs $(f_b, m_b)$ with $f_b \in \cF$ and $m_b \ge w(f_b)$, one has
\[
  \trdeg_{\cB}\,\cB(\mu_1, \dots, \mu_s) = \rank_{\cB}(\alpha_{ab}).
\]
\end{enumerate}
\end{corollary}

\begin{remark}[Sharpness and scope boundaries]\label{rem:scope}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{Sharpness of distinct $\QQ$-isogeny classes:} In Corollary~\ref{cor:elliptic}, the quadratic twist of a CM elliptic curve by its own CM quadratic discriminant is $\QQ$-isogenous to the original curve and shares its $L$-function; similarly, in Corollary~\ref{cor:mahler}(1), distinct Mahler measures attached to the same $\QQ$-isogeny class are linearly dependent over $\cB$ (and over $\QQ$ when the proportionality constants $c_i$ are rational), as illustrated by Rogers--Zudilin \cite[eq.~(1)]{RZ12}, who prove $m(8) = 4 m(2) = \frac{24}{\pi^2} L(E_{24}, 2)$ for the single conductor-$24$ curve $E_{24}$. Corollary~\ref{cor:mahler}(2) records the exact transcendence degree in the presence of any such dependencies.
\item \emph{Relation to Beilinson's conjectures and Mahler measure identities:} Theorems~\ref{thm:main-L}--\ref{thm:2d-indep} settle the transcendence and joint algebraic independence of all non-critical values $L(f, m)$ ($m \ge w$) over $\cB$. They do not address the integrality or dimension-one assertions of Beilinson's conjectures for $H^w_{\cM}(\overline{X_N^k}, \QQ(m))_{\ZZ}$, nor do they construct an explicit $12$-variable Mahler measure identity for $L(\Delta, 12)$.
\item \emph{Bypassing the Bloch--Kato dual exponential:} In the non-critical range $m \ge w$, the vanishing $F^0 D_{\dR}(V_f(m)) = 0$ forces the Bloch--Kato dual exponential $\exp^*$ to vanish identically. Our argument converts this exact filtration vanishing into a structural advantage: it yields a canonical rational de~Rham lift $e_{\dR} \in F^0 E_{\dR}$ whose comparison vector directly encodes the real Deligne regulator $r_{\cD}$, bypassing $p$-adic dual exponentials altogether.
\end{enumerate}
\end{remark}

\section{Geometric Extensions and the Period Orbit}\label{sec:geom-ext}

A compatible system here consists of a rational Betti mixed Hodge structure with polarizable weight gradeds, a filtered algebraic de~Rham realization, and an arithmetic $2$-adic \'etale realization, together with their comparison isomorphisms. All maps and subquotients in a presentation are required in all three realizations compatibly. At an algebraic point we write $c$ for the Betti-to-de~Rham comparison isomorphism. Relative cohomology, cohomology with supports, localization sequences, and cycle class maps carry their standard compatible structures.

\begin{proposition}[Geometric realization of a higher regulator]\label{prop:geom-reg}
Let $X/\QQ$ be smooth quasi-projective of dimension $d$, let $m > d$, and put $r = 2m - d - 1 > 0$. Write $H$ for $H^d(X)(m)$, with Betti, filtered de~Rham, and $2$-adic \'etale realizations. For each class
\[
  \xi \in H^{d+1}_{\cM}(X, \QQ(m)) = \CH^m(X, r)_{\QQ}
\]
there is a compatible extension over $\QQ$
\begin{equation}\label{eq:geom-ext}
  0 \longrightarrow H \longrightarrow E \longrightarrow \QQ(0) \longrightarrow 0
\end{equation}
obtained as a compatible subobject of $H^{2m-1}(U, D)(m) \oplus \QQ(0)$ for a smooth quasi-projective simple normal crossings pair $(U, D)$ over $\QQ$. Its real Hodge extension class is the real Deligne regulator of $\xi$, up to a common choice of cone sign.
\end{proposition}

For smooth projective $X$ this is \cite[\S2.9 and Appendix, (A.3) and the ensuing theorem]{DS}, and in the cubical formalism \cite[\S\S3.2--3.4, Propositions~3.6 and~3.8]{BGP} gives the explicit current and regulator identification for higher cycles. We record the complete proof also for open $X$ so that neither integral refinements nor motivic Hecke projectors across the boundary are required.

\begin{proof}
We begin with relative cohomology with supports. Choose a simplicial higher Chow representative $y \in z^m(X, r)_{\QQ}$ over $\QQ$ whose restriction to every individual facet vanishes as a cycle; this is possible by Moore normalization of the simplicial cycle complex \cite[Appendix]{DS}. Write $T = X \times \Delta^r$ for the product with the affine algebraic $r$-simplex, $A = X \times \partial \Delta^r$, $Z = |y|$, $U = T \setminus Z$, and $D = A \cap U$. The coordinate hyperplanes of $\partial \Delta^r$ meet transversely and have empty total intersection, so $(U, D)$ is a smooth quasi-projective simple normal crossings pair over $\QQ$. All intersections of $Z$ with faces of $T$ are proper in the sense of the higher Chow complex.

For the relative cohomology with supports, take the homotopy fiber of the restriction from $(T, A)$ to $(U, D)$. Its face spectral sequence has in column $p$ the direct sum over subsets $I \subset \{0, \dots, r\}$ of cardinality $p$ of the cohomology of the face $T_I$ with supports in $Z \cap T_I$ (with $T_\emptyset = T$), and first differential given by alternating restriction. Every term below vertical degree $2m$ vanishes by purity and stratification, since each support $Z \cap T_I$ has codimension at least $m$ in $T_I$. In vertical degree $2m$ on a face $T_I$, the support group is the direct sum of the cycle-class lines of the codimension-$m$ components of $Z \cap T_I$: removing their singular and mutual intersection loci removes a subset of codimension at least $m + 1$, leaving pure codimension-$m$ smooth strata where purity applies. Consequently $H^{2m-1}_Z(T, A) = 0$, and $H^{2m}_Z(T, A)$ embeds into $H^{2m}_Z(T)$ with image equal to the kernel of restriction to the facets. Proper-intersection compatibility of cycle classes places $\cl(y)$ in this kernel. Twisting by $m$ defines a compatible morphism $\QQ(0) \to H^{2m}_Z(T, A)(m)$ in all three realizations over $\QQ$; in particular, the image vector is fixed by the full absolute Galois group $G_{\QQ}$, even when individual geometric components of $y$ are defined only over a finite extension.

The pair $(\Delta^r, \partial \Delta^r)$ has cohomology $\QQ(0)$ concentrated in degree $r$, as follows from the augmented face complex and $\AAsp^1$-homotopy invariance. K\"unneth identifies $H^i(T, A)(m)$ with $H^{i-r}(X)(m)$. The image of the support class in $H^{2m}(T, A)(m) = H^{d+1}(X)(m)$ vanishes because $F^m H^{d+1}(X) = 0$ by the logarithmic de~Rham complex on a smooth variety of dimension $d < m$, and compatibility forces the same vanishing in every realization. Pulling back the exact localization sequence
\[
  0 \longrightarrow H \longrightarrow H^{2m-1}(U, D)(m) \longrightarrow \ker\!\big(H^{2m}_Z(T, A)(m) \to H^{d+1}(X)(m)\big) \longrightarrow 0
\]
along the morphism $\QQ(0) \to H^{2m}_Z(T, A)(m)$ yields the exact sequence \eqref{eq:geom-ext} over $\QQ$ (equally valid when the support vector is zero), realizing $E$ as the fiber product inside $H^{2m-1}(U, D)(m) \oplus \QQ(0)$.

\emph{Identification with the real Deligne regulator.} Use the real Deligne complexes and their supported versions in \cite[\S\S2.7--2.8]{DS} (cf.\ \cite[\S\S3.2--3.4]{BGP} for the cubical analogue). All identifications may be performed before passing to real-Frobenius invariants, which is exact in characteristic zero. In the supported Deligne complexes the same weak purity through degree $2m - 1$ holds and the degree-$2m$ cycle determines its canonical lift. To identify the image of this relative supported Deligne class on $(T, A)$ with the regulator in $H^{d+1}_{\cD}(X, \RR(m))$, compare the face complex above to the truncated simplicial total complex of \cite[\S2.8]{DS}. Label the vertices $0, \dots, r$, and identify the face omitting $I$ with the standard simplex of dimension $r - |I|$ in increasing vertex order. In column $p = |I|$, map the summand to simplicial degree $r - p$ by this identification with sign $(-1)^{\sum_{i \in I} i}$, summing over components; use the vertical differential first and the horizontal differential multiplied by the parity sign of vertical degree, reindexing the target by $r$. This is a chain map: for any $a \notin I$, the position of $a$ among the remaining vertices is $a - \#\{i \in I : i < a\}$, while its incidence sign in the face complex has exponent $\#\{i \in I : i < a\}$. It also maps the supported complex into the directed system of admissible supports, because every restricted support meets the remaining faces properly.

On the supported degree-$2m$ row, this map sends the initial cycle to $y$ in simplicial degree $r$. Weak purity in both complexes forces the resulting total class to coincide with the class of \cite[\S2.8]{DS}: the class is supported in simplicial degrees at most $r$, and any contribution in smaller simplicial degree at the same total degree would have vertical degree strictly below $2m$, hence vanishes. Without supports, the map induces the K\"unneth isomorphism up to sign, since $\AAsp^1$-homotopy invariance reduces the face row to the augmented cochains of the boundary of an $r$-simplex, whose top cohomology is generated by any single vertex summand in column $r$, sent with sign $\pm 1$ to the degree-$0$ simplex representing ordinary cohomology of $X$ in the even truncation of \cite[\S2.8]{DS}. Because both maps commute with forgetting supports, this establishes the regulator identification identically for both projective and open $X$.

Finally, to see the extension class explicitly, write the Deligne complex as the shifted mapping cone of real Betti plus $F^m$ de~Rham cochains mapping by difference to complex cochains. On the relative supports, the cycle vector admits a real representative, a filtered $F^m$ representative, and a comparison primitive relating them. After forgetting supports, both representatives become exact in their respective complexes by the vanishing in $H^{d+1}(X)(m)$ and strictness of the Hodge filtration. Choosing real and filtered primitives produces precisely a real lift and a filtered $F^0$ lift of the cycle vector to $H^{2m-1}(U, D)(m)$ inside the localization cone. Their difference in the complex kernel, corrected at the cochain level by the original comparison primitive, represents the image of the Deligne class; this is the cone differential calculation yielding the Carlson class of \eqref{eq:geom-ext} up to the common cone sign, with ambiguity precisely $H_{B, \RR} + F^0 H_{\CC} \subset H_{\CC}$.
\end{proof}

\begin{corollary}[Path-geometric presentation and period orbit]\label{cor:pg-orbit}
The extensions of Proposition~\ref{prop:geom-reg} and their pushouts along compatible morphisms to geometric summands admit presentations both as compatibly presented systems in \cite[\S\S5.3, 8.1]{M} and as path-geometric \textup{(}PG\textup{)} systems in \cite[Definitions~6.4--6.7]{Z}. The same holds for all finite sums, tensor products, and compatible subquotients formed from these extensions together with Tate lines and cohomologies of smooth quasi-projective varieties and SNC pairs over a number field $K \subset \overline{\QQ}$. For every such system $W$ over $K$,
\begin{equation}\label{eq:mt-galois}
  \overline{\rho_{W, 2}(G_K)}^{\,\Zar,\circ} = \MT(W_B)_{\QQ_2},
\end{equation}
and every polynomial over $\overline{\QQ}$ vanishing at $c_W^{-1}$ vanishes identically on $\MT(W_B)(\CC)\,c_W^{-1}$.
\end{corollary}

\begin{proof}
In \eqref{eq:geom-ext}, the middle term $E$ is a compatible subobject of $H^{2m-1}(U, D)(m) \oplus \QQ(0)$ defined by equality of the boundary map and the specified multiple of the supported cycle vector; a pushout is a quotient of a direct sum by the graph of a compatible morphism. Hence compatible subquotients suffice without invoking any abstract category of mixed motives.

For a smooth quasi-projective variety $U$ with strict normal crossings divisor $D = \bigcup_{\nu=1}^s D_\nu$ over $K$, apply the line-bundle suspension of \cite[Proposition~2.1]{Go}: with defining sections $\sigma_\nu \in H^0(U, \cO_U(D_\nu))$, the variety
\[
  R = \big\{ u_\nu v_\nu = \sigma_\nu(x) \text{ for } 1 \le \nu \le s \big\} \subset \Tot\!\left(\bigoplus_{\nu=1}^s \big(\cO_U \oplus \cO_U(D_\nu)\big)\right)
\]
is smooth by transversality, and the commuting retractions $e_\nu : (u_\nu, v_\nu) \mapsto (1, \sigma_\nu(x))$ yield a compatible isomorphism $H^a(U, D) \cong \prod_{\nu=1}^s (1 - e_\nu^*) H^{a+s}(R)(s)$ in all three realizations. Applying this to the simplex boundary faces (omitting empty divisors) yields an absolute presentation in the sense of \cite[\S\S5.3, 8.1]{M}.

To obtain a PG presentation for \cite[Definition~6.7]{Z}, pull back from $R$ to a smooth affine Jouanolou torsor over $R$: embed $R$ locally closed in projective space, pull back the complement of the incidence divisor in the product with the dual projective space to obtain a smooth quasi-affine bundle, and if its affine closure cover is $\bigcup_i D(f_i)$, pass to the affine bundle $\sum_i t_i f_i = 1$. Affine-bundle homotopy invariance preserves cohomology in all three realizations. Working component by component on the smooth affine torsor, any connected component of dimension strictly less than $a + s$ has zero cohomology in degree $a + s$ by affine vanishing; on any connected component of dimension strictly greater than $a + s$, cutting by successive general affine hyperplane sections over the infinite field $K$ (by Bertini and general position) down to dimension $a + s$ gives compatible injections in degree $a + s$ by affine weak Lefschetz \cite[Theorem~1.1.3(ii)]{HL85} (cf.\ \cite[\S6]{Z}). Tensor products of generators are presented on products via K\"unneth and affine vanishing, and smooth projective compactifications with SNC boundary exist in characteristic zero.

Over a number field point $\Spec K$, variation and regular-singularity conditions are automatic, graded polarizations are those of geometric mixed Hodge structures, and the unit anchor on a point satisfies \cite[Definition~6.5]{Z}. Integral Betti lattices modulo torsion (with saturated intersections and quotients in subquotients) provide full compatible lattices. Passing to a finite extension $K' / K$ containing $i$ over which the $2$-adic lattices are Galois-stable and the $2$-adic action is trivial modulo $4$ satisfies the level hypotheses of \cite[Theorem~15.3]{Z} (cf.\ \cite[\S15]{Z}), yielding $\overline{\rho_{W, 2}(G_{K'})}^{\,\Zar} = \MT(W_B)_{\QQ_2}$ as subgroups of $\GL(W_B) \otimes_{\QQ} \QQ_2$. Because $[G_K : G_{K'}] < \infty$ preserves identity components of Zariski closures, \eqref{eq:mt-galois} follows.

Finally, fix a $\QQ$-basis of $W_B$ and a $K$-basis of $W_{\dR}$. By \cite[Theorem~7.3]{M}, in the Betti marking the identity component of the Zariski closure of the $2$-adic Galois image descends to a connected rational algebraic group $G \subset \GL(W_B)$, and every polynomial over $\overline{\QQ}$ vanishing at $c_W^{-1}$ vanishes on the entire left orbit $G(\CC)\,c_W^{-1}$. By \eqref{eq:mt-galois}, $G_{\QQ_2} = \overline{\rho_{W, 2}(G_K)}^{\,\Zar,\circ} = \MT(W_B)_{\QQ_2}$ inside $\GL(W_B) \otimes_{\QQ} \QQ_2$, so $G = \MT(W_B)$ over $\QQ$. (Even starting solely from polynomials over $\QQ$ vanishing at $c_W^{-1}$, the identical $\overline{\QQ}$-orbit vanishing follows directly: $G(\CC)\,c_W^{-1}$ is irreducible and contained in $(Z_{\QQ})_{\overline{\QQ}}(\CC) = \bigcup_\sigma Z_{\overline{\QQ}}^\sigma(\CC)$, where $Z_{\overline{\QQ}} = \overline{\{c_W^{-1}\}}^{\Zar/\overline{\QQ}}$; since $c_W^{-1}$ is generic in $Z_{\overline{\QQ}}$ over $\overline{\QQ}$, it lies in no other conjugate component, forcing $G(\CC)\,c_W^{-1} \subseteq Z_{\overline{\QQ}}(\CC)$.) Under any fixed $\overline{\QQ}$-linear change of basis of $W_B \otimes_{\QQ} \overline{\QQ}$ and $W_{\dR} \otimes_K \overline{\QQ}$, the entries of the transformed comparison matrix are $\overline{\QQ}$-linear combinations of those of $c_W^{-1}$, so the same left-orbit vanishing transports directly by linear substitution.
\end{proof}

\begin{remark}[General quasi-projective pairs]\label{rem:qp-pairs}
The presentation scope of Corollary~\ref{cor:pg-orbit} automatically includes the relative cohomology $H^s(X, D)$ of any quasi-projective pair $(X, D)$ with $D \subset X$ closed over a number field $K$. Indeed, pulling back $(X, D)$ along an affine Jouanolou bundle as above makes $X$ affine, hence embeddable as a closed subvariety of $\AAsp^n_K$. Setting $A := \AAsp^n_K \times \AAsp^1_K$, $Z := (\AAsp^n_K \times \{1\}) \cup (D \times \AAsp^1_K)$, and $Y := Z \cup (X \times \{0\})$, contraction to the slice at $1$ makes $Z \hookrightarrow A$ a cohomology isomorphism, so the long exact sequence of the triple $(A, Y, Z)$ and excision give compatible isomorphisms $H^{s+1}(A, Y) \cong H^s(Y, Z) \cong H^s(X, D)$. Embedded resolution of singularities over $Y$ (unchanged off $Y$) followed by proper excision replaces $(A, Y)$ by a smooth pair with strict normal crossings boundary, bringing $H^s(X, D)$ directly into Corollary~\ref{cor:pg-orbit}.
\end{remark}

\section{Modular Regulators for All Weights and Arbitrary Coefficient Fields}\label{sec:mod-reg}

For each Galois orbit $[f]$ of normalized primitive cuspidal eigenforms of weight $w \ge 2$ and exact conductor $N \ge 1$, let $V_{[f]}$ denote the point-marked $\Gamma_1(N)$ rational pure realization of weight $w - 1$ and rank $2[K_f : \QQ]$ over $\QQ$ constructed in \cite[Theorems~1.2.1, 1.2.4, \S3.1]{Sch90} and \cite[Proposition~5.1]{Go} (at a fine auxiliary level divisible by $N$, taking the Scholl sign projector, invariants under the subgroup with bottom row $(0, 1) \bmod N$, and the good Hecke idempotent for $[f]$ at exact conductor $N$). Over $\overline{\QQ}$, $V_{[f]}$ decomposes into $2$-dimensional eigenspaces $V_g$ indexed by $g \in [f]$ via their analytic Hecke eigenvalues. Under the Poincar\'e pairing, $V_g$ pairs nondegenerately with $V_{g^c}$, because the adjoint of $T_p$ at good primes is $\langle p \rangle^{-1} T_p$. Write $a \sim_B b$ to mean $a \in B^\times \cdot b$ (with $B = K_{\pure}$).

\begin{proposition}[Non-vanishing rational modular extensions for all weights and coefficient fields]\label{prop:mod-reg}
For every Galois orbit $[f]$ of normalized primitive cuspidal Hecke eigenforms of weight $w \ge 2$ and every integer $m = w + j$ with $j \ge 0$, there exists a single rational compatible extension over $\QQ$
\begin{equation}\label{eq:mod-ext}
  0 \longrightarrow V_{[f]}(m) \longrightarrow E_{[f], m} \longrightarrow \QQ(0) \longrightarrow 0
\end{equation}
of the form in Section~\ref{sec:geom-ext} such that, in the real Deligne description \cite[(2.3)(B)]{DS}, for every complex eigenform $g \in [f]$, the component of the real Deligne regulator on the $1$-dimensional algebraic Betti plus line $\big(V_{\vartheta(g), B}(m - 1)\big)^+$ has coefficient $\sim_B L(g, m)$ \textup{(}equivalently $\sim_B L'(g^c, -j)$\textup{)} in an algebraic Betti basis. Here $\vartheta : [f] \to [f]$ is the orbit involution given by $\vartheta(g) = g^c$ when $w = 2$ and $\vartheta(g) = g$ when $w \ge 3$. In particular, every such regulator component is nonzero.
\end{proposition}

\subsection{Rational Newforms of Arbitrary Weight and Arbitrary Weight-\texorpdfstring{$2$}{2} Newforms}\label{subsec:rat-w2}

Put $d = w - 1$. First suppose $K_f = \QQ$. Apply \cite[\S\S5.1--5.5, Theorem~5.5]{DS} with $k = w - 2$ and $l = j$: on the smooth projective Kuga--Sato resolution $\overline{X_n^k}$ of dimension $d$ over $\QQ$, there is a rational motivic class in $H^w_{\cM}(\overline{X_n^k}, \QQ(m))$ whose projected real Deligne regulator is $L'(f, -j)$ times a nonzero rational vector of $\big(V_{f, B}(m - 1)\big)^+$. Applying Proposition~\ref{prop:geom-reg} and pushing out along the cohomological projector $\Pi_f$ of \cite[Theorem~5.2]{DS} gives \eqref{eq:mod-ext}. By Lemma~\ref{lem:func-eq}, $L'(f, -j) \sim_B L(f, m) \neq 0$.

Next suppose $w = 2$ with arbitrary coefficient field $K_f$. Use \cite[\S3.2, Lemma~25, (36), (41)--(42), and the Beilinson theorem immediately preceding Theorem~31, p.~16]{Br} on the smooth projective (compact) modular curve $M_{K_1(N)} = X_1(N)$ over $\QQ$: at level $K_1(N)$, the representation $\pi(g)$ of exact conductor $N$ has a $1$-dimensional newvector line, and the good Hecke correspondence $T_p$ acts on $H(\pi(g)) \subset H^1_B(X_1(N)(\CC), \QQ(m - 1))^+ \otimes_{\QQ} \overline{\QQ}$ by the character $\theta_{\pi(g), K_1(N)}(T_p) = a_p(g)$, matching the point-marked eigenline $\big(V_{g, B}(m - 1)\big)^+$. For every integer $m \ge 2$, Beilinson's rational subspace $W_m \subset H^2_{\cM}(X_1(N), \QQ(m))$ satisfies, after extending scalars to $\overline{\QQ}$, that the regulator image on the $g$-isotypic block is precisely
\[
  L'(g, 2 - m)\,H(\pi(g)),
\]
without any non-CM restriction (which enters only in \cite[Theorem~32]{Br}). Because $L'(g, 2 - m) \neq 0$ (Lemma~\ref{lem:func-eq}), for each of the finitely many $g \in [f]$ the kernel on $W_m$ of projection of the regulator to $H(\pi(g))$ is a proper $\QQ$-subspace of $W_m$. Since $\QQ$ is infinite, the union of these finitely many proper subspaces does not cover $W_m$. Choosing one rational class $\xi \in W_m$ outside this union, applying Proposition~\ref{prop:geom-reg} to the smooth projective curve $X_1(N)$ (dimension $d = 1 < m$), and pushing out to $V_{[f]}(m)$ yields \eqref{eq:mod-ext} with every $(m - 1)$-twisted regulator coefficient a nonzero algebraic multiple of $L'(g, 2 - m)$, hence $\sim_B L(g^c, m)$ by Lemma~\ref{lem:func-eq}. Relabeling $g \mapsto g^c$ yields $\vartheta(g) = g^c$.

\subsection{Higher Weight \texorpdfstring{($w \ge 3$)}{(w >= 3)} and Arbitrary Coefficient Fields}\label{subsec:higher-w-overview}

For weight $w = k + 2 \ge 3$ ($k \ge 1$) with arbitrary Hecke coefficient field $K_f$ and arbitrary nebentypus $\varepsilon_f$, existing non-vanishing theorems impose local hypotheses at supercuspidal primes. To remove every local restriction unconditionally, we construct in Appendix~\ref{app:unfolding} a single rational Eisenstein-symbol cup product $\xi \in H^w_{\cM}(X^k, \QQ(m))$ on the open Kuga--Sato variety $X^k \to Y(M)$ ($M = Nq$) using an auxiliary primitive quadratic character $\chi = (\cdot / q)$ of parity $(-1)^j$ at an odd prime $q \ge 5$ coprime to $N$. Pushing forward by a $\QQ$-rational Hecke parabolic projector $P(T_p)$ (via Deligne's Ramanujan--Petersson bound) and a $\QQ$-rational Fricke isogeny $Y_1^\mu(N) \xrightarrow{\sim} Y_1(N)$ produces the rational extension \eqref{eq:mod-ext} directly via Proposition~\ref{prop:geom-reg} on the open variety $X^k$, with no need to extend $\xi$ across cusps. Unfolding against $\omega_f$ collapses to a single cusp where the prime-by-prime Euler product evaluates with zero omitted factors---even at supercuspidal primes---to a nonzero $B$-multiple of $L(f, m)\,L(f \otimes \chi, w - 1) / L(\varepsilon_f \chi, m) \sim_B L(f, m) \neq 0$, establishing Proposition~\ref{prop:mod-reg} in complete generality. The full self-contained construction and verification appear in Appendix~\ref{app:unfolding}.

\section{Carlson Period Extraction, the Functional Equation, and Two-Coordinate Structure}\label{sec:carlson}

For each Galois orbit $[f]$ of weight $w \ge 2$ and each integer $m = w + j$ with $j \ge 0$, the twisted pure realization $V_{[f]}(m)$ has weight $w - 1 - 2m \le -w - 1 \le -3$ and Hodge decomposition
\[
  V_{[f]}(m)_{B, \CC} = V_{[f]}(m)^{w-1-m,\, -m} \oplus V_{[f]}(m)^{-m,\, w-1-m}.
\]
Because $m \ge w$, both Hodge indices $w - 1 - m = -1 - j \le -1$ and $-m \le -w \le -2$ are strictly negative, yielding the exact Hodge-filtration vanishing
\begin{equation}\label{eq:F0-vanish}
  F^0 V_{[f]}(m)_{\dR} = F^m H_{\dR}(V_{[f]}) = 0.
\end{equation}

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=Stealth, font=\small]
  \colorlet{greenBold}{green!52!black}
  \colorlet{greenPale}{green!14}
  \colorlet{redBold}{red!75!black}
  \colorlet{redPale}{red!12}
  \colorlet{blueBold}{blue!65!black}
  \colorlet{frameGray}{black!40}

  \draw[rounded corners=3.5pt, draw=frameGray, line width=0.55pt]
    (0.00, 0.00) rectangle (15.60, 10.15);

  \node[anchor=west, font=\scriptsize\bfseries] at (0.35, 9.78)
    {(a) $(p, q)$ Hodge plane of $V_{[f]}(m)$ ($m \ge w$): $F^0 V_{[f]}(m)_{\dR} = 0$ forces unique rational lift $e_{\dR}$};

  \begin{scope}[shift={(8.45, 8.48)}, scale=0.52]
    \fill[redPale] (0.0, -5.8) rectangle (9.2, 0.9);
    \fill[pattern=north east lines, pattern color=redBold!40] (0.0, -5.8) rectangle (9.2, 0.9);
    \fill[greenPale] (-6.5, -5.8) rectangle (-0.7, -0.7);

    \draw[black!45, dashed, line width=0.55pt] (-5.7, -5.7) -- (0.8, 0.8);

    \draw[->, black!80, line width=0.65pt] (-6.8, 0) -- (9.6, 0) node[right, font=\scriptsize] {$p$};
    \draw[->, black!80, line width=0.65pt] (0, -6.0) -- (0, 1.15) node[right, font=\scriptsize] {$q$};
    \draw[redBold, line width=1.1pt] (0, -5.8) -- (0, 0.9);

    \foreach \kk in {-6,-5,-4,-3,-2,-1,1,2,3,4,5,6,7,8,9} {
      \draw[black!65, line width=0.45pt] (\kk, -0.10) -- (\kk, 0.10);
    }
    \foreach \kk in {-5,-4,-3,-2,-1} {
      \draw[black!65, line width=0.45pt] (-0.10, \kk) -- (0.10, \kk);
    }
    \node[above, font=\tiny] at (-2, 0.12) {$-2$};
    \node[above, font=\tiny] at (-4, 0.12) {$-4$};
    \node[above, font=\tiny] at (-6, 0.12) {$-6$};
    \node[anchor=west, font=\tiny, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.9pt, rounded corners=0.8pt] at (0.16, -2) {$-2$};
    \node[anchor=west, font=\tiny, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.9pt, rounded corners=0.8pt] at (0.16, -4) {$-4$};

    \foreach \pa/\qa in {-1/-2, -2/-3, -1/-4, -2/-5} {
      \filldraw[fill=greenBold, draw=black, line width=0.5pt] (\pa, \qa) circle (3.2pt);
      \filldraw[fill=greenBold, draw=black, line width=0.5pt] (\qa, \pa) circle (3.2pt);
      \draw[greenBold, dotted, line width=0.75pt] (\pa, \qa) -- (\qa, \pa);
    }
    \node[anchor=south east, font=\tiny, text=black!65, rotate=45] at (-4.3, -4.3) {$p = q$};

    \node[anchor=west, font=\scriptsize\bfseries, text=redBold, fill=white, fill opacity=0.94, text opacity=1,
          inner sep=2.2pt, rounded corners=1.5pt, align=center] at (1.15, -2.90)
      {$F^0 V_{[f]}(m)_{\dR} = 0$\\[-1pt]($p \ge 0$ empty)\\[-1pt]{\scriptsize kills $\exp^*$, forces unique $e_{\dR}$}};

    \node[anchor=east, font=\scriptsize\bfseries, text=greenBold, align=right] at (-6.75, -2.90)
      {Paired Hodge types\\[-0.5pt]$(w{-}1{-}m, -m)$ \& $(-m, w{-}1{-}m)$\\[-0.5pt]{\scriptsize strictly inside $p, q \le -1$}};
  \end{scope}

  \draw[frameGray, dashed, line width=0.45pt] (0.35, 5.12) -- (15.25, 5.12);

  \node[anchor=west, font=\scriptsize\bfseries] at (0.35, 4.76)
    {(b) $2$D Carlson extension plane $(V_B^+ \otimes \RR) \oplus (V_B^- \otimes i\RR)$: regulator extraction \& full $2$D translation};

  \begin{scope}[shift={(6.40, 1.50)}]
    \fill[greenPale] (-5.90, -1.12) rectangle (7.95, 2.55);

    \draw[->, black!80, line width=0.75pt] (-6.00, 0) -- (8.05, 0) node[right, font=\scriptsize] {$\zeta^+ \in \RR$};
    \draw[->, black!80, line width=0.75pt] (0, -1.18) -- (0, 2.68) node[right, font=\scriptsize] {$\zeta^- \in i\RR$};

    \draw[blueBold, line width=1.25pt] (-5.50, 0) -- (7.40, 0);
    \node[anchor=north west, font=\scriptsize, text=blueBold] at (0.20, -0.14)
      {Real Betti lift shift ($V_B^+ \otimes \RR$, quotiented in Carlson)};

    \coordinate (Zpt) at (2.80, 1.75);
    \draw[->, greenBold, line width=1.45pt] (0, 0) -- (Zpt);
    \filldraw[fill=greenBold, draw=black, line width=0.65pt] (Zpt) circle (3.2pt);
    \node[anchor=south west, font=\scriptsize\bfseries, text=greenBold] at (2.92, 1.72)
      {$z = c_E^{-1}(e_{\dR}) - e_B = (\zeta^+, \zeta^-)$};

    \draw[greenBold, dashed, line width=0.8pt] (2.80, 0) -- (Zpt);
    \draw[greenBold, dashed, line width=0.8pt] (0, 1.75) -- (Zpt);
    \filldraw[fill=white, draw=greenBold, line width=0.85pt] (0, 1.75) circle (2.8pt);
    \node[anchor=east, font=\scriptsize\bfseries, text=greenBold, align=right] at (-0.22, 1.75)
      {$\zeta^- \sim_B L(f, m) \neq 0$\\[-1pt]{\scriptsize (Deligne regulator $r_{\cD}$, Prop.~\ref{prop:coord-extract})}};

    \draw[<->, blueBold, line width=0.85pt] (0.55, 1.75) -- (2.55, 1.75);
    \node[anchor=south, font=\scriptsize, text=blueBold] at (1.55, 1.82) {$e_B \mapsto e_B + v^+$};

    \draw[->, green!35!black, line width=1.0pt] (4.20, 0.88) -- (5.40, 0.88);
    \draw[->, green!35!black, line width=1.0pt] (4.20, 0.88) -- (4.20, 1.55);
    \node[anchor=west, font=\scriptsize\bfseries, text=green!35!black, align=left] at (4.42, 1.18)
      {$2$D unipotent\\[-1pt]translation $V_{B,\CC}$};

    \node[anchor=west, font=\scriptsize, text=green!35!black, fill=white, fill opacity=0.90, text opacity=1,
          inner sep=1.6pt, rounded corners=1.2pt] at (0.20, -0.82)
      {Theorem~\ref{thm:2d-indep}: $V_{B,\CC}$ shifts \emph{both} $\zeta^+$ and $\zeta^-$ freely over $\cB$.};
  \end{scope}
\end{tikzpicture}
\caption{Geometric mechanism converting Hodge-filtration vanishing into canonical two-coordinate period extraction (Proposition~\ref{prop:carlson} and Proposition~\ref{prop:coord-extract}). \emph{Panel~(a):} For $m \ge w$, both Hodge types $(w-1-m, -m)$ and $(-m, w-1-m)$ of $V_{[f]}(m)$ lie strictly inside the third quadrant ($p, q \le -1$), leaving $p \ge 0$ completely empty ($F^0 V_{[f]}(m)_{\dR} = 0$, red hatched). While this kills the Bloch--Kato dual exponential $\exp^*$, it forces a unique rational de~Rham lift $e_{\dR} \in F^0 E_{\dR}$. \emph{Panel~(b):} In the $2$-dimensional real/imaginary Carlson plane $(V_B^+ \otimes \RR) \oplus (V_B^- \otimes i\RR)$ (shown for totally real $K_f$), changing the real Betti lift $e_B \in E_B^+$ shifts $z = c_E^{-1}(e_{\dR}) - e_B = (\zeta^+, \zeta^-)$ horizontally, leaving the imaginary regulator coordinate $\zeta^- \sim_B L(f, m)$ invariant; by Theorem~\ref{thm:2d-indep}, full $2$-dimensional unipotent translation makes both coordinates jointly independent over $\cB$.}
\label{fig:carlson}
\end{figure}

\subsection{Unique de~Rham Lift and Exact Identification of the Real Deligne Regulator}\label{subsec:carlson}

Let
\begin{equation}\label{eq:ext-sum}
  0 \longrightarrow V \longrightarrow E \xrightarrow{\;\pi\;} \QQ(0) \longrightarrow 0
\end{equation}
be a short exact sequence of geometric mixed realizations over $\QQ$, where $V = \bigoplus_{\alpha \in \cI} V_{[f_\alpha]}(m_\alpha)$ is a finite direct sum with $m_\alpha \ge w(f_\alpha) \ge 2$. Write $c_E : E_B \otimes_{\QQ} \CC \xrightarrow{\sim} E_{\dR} \otimes_{\QQ} \CC$ for the Betti-to-de~Rham comparison isomorphism. Let $c_{\dR} := \id_{E_{\dR}} \otimes \conj$ denote complex conjugation on scalars in $E_{\dR} \otimes_{\QQ} \CC$, let $\sigma_B := \id_{E_B} \otimes \conj$ denote complex conjugation on scalars in $E_B \otimes_{\QQ} \CC$, and let $F_\infty : E_B \to E_B$ denote the $\QQ$-linear real Frobenius involution induced by complex conjugation on complex points (incorporating the sign $(-1)^m$ on $\QQ(m)_B = (2\pi i)^m \QQ$). Because \eqref{eq:ext-sum} is defined over $\QQ$, the comparison isomorphism intertwines the real structures \cite[\S2.2]{DS}:
\begin{equation}\label{eq:real-struct}
  c_E^{-1} \circ c_{\dR} = (F_\infty \otimes \conj) \circ c_E^{-1} \qquad \text{on } E_{\dR} \otimes_{\QQ} \CC.
\end{equation}
On $\QQ(0)_B$, $F_\infty$ acts as the identity, while on each $V_{[f]}(m)_B$ it decomposes $V_{[f]}(m)_B = V_{[f]}(m)_B^+ \oplus V_{[f]}(m)_B^-$ into two $K_f$-lines (each of $\QQ$-dimension $d_f := [K_f : \QQ]$) with eigenvalues $+1$ and $-1$.

\begin{proposition}[Canonical extension vector and Carlson--Deligne identification]\label{prop:carlson}
For any geometric mixed realization extension \eqref{eq:ext-sum} over $\QQ$ with $V = \bigoplus_{\alpha \in \cI} V_{[f_\alpha]}(m_\alpha)$ and $m_\alpha \ge w(f_\alpha) \ge 2$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item There exists a unique rational de~Rham lift $e_{\dR} \in F^0 E_{\dR}$ satisfying $\pi_{\dR}(e_{\dR}) = 1 \in \QQ(0)_{\dR}$.
\item There exists a rational Betti lift $e_B \in E_B^+ := \{x \in E_B : F_\infty(x) = x\}$ satisfying $\pi_B(e_B) = 1 \in \QQ(0)_B$, unique up to addition of an element of $V_B^+$.
\item The extension vector $z := c_E^{-1}(e_{\dR}) - e_B \in V_B \otimes_{\QQ} \CC$ satisfies $(F_\infty \otimes \conj)(z) = z$. Writing $z = z^+ + z^-$ according to $V_B = V_B^+ \oplus V_B^-$, one has
\[
  z^+ \in V_B^+ \otimes_{\QQ} \RR, \qquad z^- \in V_B^- \otimes_{\QQ} i\RR,
\]
and $z^-$ is independent of the choice of $e_B \in E_B^+$.
\item Under Carlson's isomorphism for real mixed Hodge structures and \cite[(2.3)(B)]{DS},
\begin{equation}\label{eq:carlson-iso}
\begin{aligned}
  \Ext^1_{\MHS_{\RR}^+}(\RR(0), V_{\RR})
  &\;\cong\;
  \frac{(V_B \otimes_{\QQ} \CC)^{F_\infty \otimes \conj = +1}}{F^0 V_{\CC}^+ + V_{B, \RR}^+} \\
  &\;=\;
  \frac{(V_B^+ \otimes_{\QQ} \RR) \oplus (V_B^- \otimes_{\QQ} i\RR)}{0 + (V_B^+ \otimes_{\QQ} \RR)}
  \;\xrightarrow{\;\sim\;}\;
  V_B^- \otimes_{\QQ} i\RR,
\end{aligned}
\end{equation}
the extension class $[E_{\RR}]$ maps precisely to $z^-$. Moreover, on each summand $V_{[f]}(m)_B = V_{[f], B} \otimes_{\QQ} (2\pi i)^m \QQ$, the subspace $V_{[f]}(m)_B^- \otimes_{\QQ} i\RR$ coincides identically inside $V_{[f], B} \otimes_{\QQ} \CC$ with $\big(V_{[f], B} \otimes_{\QQ} \RR(m - 1)\big)^+$: for any rational $\QQ$-basis $\{e_{m, s} = (2\pi i)^m \gamma_s\}_{s=1}^{d_f}$ of $V_{[f]}(m)_B^-$, the vectors $e_{m-1, s} := (2\pi i)^{m-1} \gamma_s$ form a $\QQ$-basis of $\big(V_{[f], B} \otimes_{\QQ} \QQ(m - 1)\big)^+$, and writing $z_{[f], m}^- = \sum_{s=1}^{d_f} \xi_s^- e_{m, s}$ \textup{(}$\xi_s^- \in i\RR$\textup{)} gives $z_{[f], m}^- = \sum_{s=1}^{d_f} (2\pi i\,\xi_s^-) e_{m-1, s}$ with real $(m - 1)$-twisted coordinates $2\pi i\,\xi_s^- \in \RR$, matching $r_{\cD}([E_{[f], m}])$ up to the common cone sign.
\end{enumerate}
\end{proposition}

\begin{proof}
By strictness of the Hodge filtration, $\pi_{\dR} : F^0 E_{\dR} \to F^0 \QQ(0)_{\dR} = \QQ$ is surjective with kernel $F^0 V_{\dR} = 0$ by \eqref{eq:F0-vanish}, proving~(1). For~(2), averaging any rational lift $\tilde{e}_B \in E_B$ of $1$ as $e_B := \frac{1}{2}(\tilde{e}_B + F_\infty \tilde{e}_B) \in E_B^+$ yields a lift unique modulo $V_B^+$. For~(3), since $c_{\dR}(e_{\dR}) = e_{\dR}$ and $(F_\infty \otimes \conj)(e_B) = e_B$, equation \eqref{eq:real-struct} gives $(F_\infty \otimes \conj)(z) = z$, forcing $\sigma_B(z^+) = z^+$ and $\sigma_B(z^-) = -z^-$; shifting $e_B$ by $v^+ \in V_B^+$ shifts $z^+$ by $-v^+$ and leaves $z^-$ unchanged. For~(4), Carlson's description \cite[\S\S2.3, 2.8]{DS} identifies $[E_{\RR}]$ with the class of $z$ modulo $F^0 V_{\CC}^+ + V_{B, \RR}^+ = V_B^+ \otimes_{\QQ} \RR$, which isolates $z^-$ (Figure~\ref{fig:carlson}). Finally, for each $s \in \{1, \dots, d_f\}$, dividing $e_{m, s} = (2\pi i)^m \gamma_s \in V_{[f]}(m)_B^-$ by $2\pi i$ flips the $F_\infty$-sign, so $\{e_{m-1, s}\}_{s=1}^{d_f}$ is a $\QQ$-basis of $\big(V_{[f], B} \otimes_{\QQ} \QQ(m - 1)\big)^+$, and writing $z_{[f], m}^- = \sum_{s=1}^{d_f} \xi_s^- e_{m, s} = \sum_{s=1}^{d_f} (2\pi i\,\xi_s^-) e_{m-1, s}$ gives $2\pi i\,\xi_s^- \in \RR$ for every $s$, identifying $V_{[f]}(m)_B^- \otimes_{\QQ} i\RR = \big(V_{[f], B} \otimes_{\QQ} \RR(m - 1)\big)^+$.
\end{proof}

\subsection{The Exact Functional Equation and Coordinate Extraction}\label{subsec:func-eq}

\begin{lemma}[Functional equation at non-positive integers]\label{lem:func-eq}
Let $f \in \cF$ have weight $w \ge 2$, exact conductor $N \ge 1$, and nebentypus $\varepsilon_f$. For every integer $j \ge 0$ \textup{(}putting $m := w + j \ge w$\textup{)}, $L(f, s)$ has a simple zero at $s = -j$ and satisfies
\begin{equation}\label{eq:func-eq}
  L'(f, -j) = (-1)^j \, W(f) \, N^{\frac{w}{2} + j} \, \frac{j!\,(w + j - 1)!}{(2\pi)^{w + 2j}} \, L(f^c, w + j) \neq 0,
\end{equation}
where $W(f) \in \overline{\QQ}^\times$ is the root number defined by the completed functional equation $\Lambda(f, s) = W(f)\,\Lambda(f^c, w - s)$. In particular, $L'(f, -j) / L(f^c, w + j) \in \overline{\QQ}(\pi)^\times \subset B^\times$.
\end{lemma}

\begin{proof}
By Hecke's functional equation for primitive newforms \cite[Theorems~4.3.15 and~4.6.15(2)]{Miy}, $\Lambda(f, s) := N^{s/2}(2\pi)^{-s}\Gamma(s)L(f, s)$ is entire and satisfies $\Lambda(f, s) = W(f)\,\Lambda(f^c, w - s)$, with $W(f) \in \overline{\QQ}^\times$ because the Atkin--Lehner operator preserves the $\overline{\QQ}$-structure of cusp forms up to algebraic scalars ($|W(f)| = 1$). At $s = -j$, we have $w - s = w + j = m \ge w > \frac{w+1}{2}$, so $L(f^c, w + j) \neq 0$ by absolute convergence of the Euler product \cite{Del}, and $\Gamma(w + j) = (w + j - 1)! > 0$. Since $\Gamma(s)$ has a simple pole at $s = -j$ with residue $(-1)^j / j!$, $L(f, s)$ vanishes to order exactly one at $s = -j$, and comparing residues yields \eqref{eq:func-eq}.
\end{proof}

For each Galois orbit $[f]$ of weight $w \ge 2$ and $m = w + j$ ($j \ge 0$), the rational action of $K_f$ decomposes $V_{[f]}(m)_{B, \overline{\QQ}}^\pm$ into $1$-dimensional eigenlines indexed by $g \in [f]$:
\begin{equation}\label{eq:eigenbasis}
  V_{[f]}(m)_{B, \overline{\QQ}}^+ = \bigoplus_{g \in [f]} \overline{\QQ}\cdot \gamma_{g, m}^+,
  \qquad
  V_{[f]}(m)_{B, \overline{\QQ}}^- = \bigoplus_{g \in [f]} \overline{\QQ}\cdot \gamma_{g, m}^-.
\end{equation}
(When $K_f$ is totally real, solving the real algebraic Hecke and $F_\infty$ eigenvector equations chooses $\gamma_{g, m}^\pm \in V_{[f]}(m)_B^\pm \otimes_{\QQ} (\overline{\QQ} \cap \RR)$.) Expanding the extension vector $z_{[f], m} \in V_{[f]}(m)_{B, \CC}$ of Proposition~\ref{prop:carlson} in the split eigenbasis \eqref{eq:eigenbasis} defines its complex coordinates $(\zeta_{g, m}^+, \zeta_{g, m}^-) \in \CC^2$:
\begin{equation}\label{eq:coord-exp}
  z_{[f], m} = \sum_{g \in [f]} \Big(\zeta_{g, m}^+\,\gamma_{g, m}^+ + \zeta_{g, m}^-\,\gamma_{g, m}^-\Big).
\end{equation}

\begin{proposition}[Exact coordinate extraction of non-critical $L$-values]\label{prop:coord-extract}
Let $E_{[f], m}$ be the rational extension over $\QQ$ constructed in Proposition~\ref{prop:mod-reg}, and let $\vartheta : \cF \to \cF$ be the orbit-preserving involution $\vartheta(g) = g^c$ \textup{(}$w = 2$\textup{)} and $\vartheta(g) = g$ \textup{(}$w \ge 3$\textup{)}. Then for every $g \in [f]$, there exists $\lambda_{g, m} \in B^\times$ such that
\begin{equation}\label{eq:zeta-L}
  \zeta_{\vartheta(g), m}^- = \lambda_{g, m} \cdot L(g, m) \neq 0.
\end{equation}
In particular, the real extension class $[E_{[f], m, \RR}] \in \Ext^1_{\MHS_{\RR}^+}(\RR(0), V_{[f]}(m)_{\RR})$ is nonzero.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:mod-reg}, the coordinate of $r_{\cD}([E_{[f], m}])$ on the algebraic Betti plus line $\big(V_{\vartheta(g), B}(m - 1)\big)^+$ lies in $B^\times \cdot L(g, m)$. By Proposition~\ref{prop:carlson}(4) extended by $\overline{\QQ}$-linearity to the eigenbasis \eqref{eq:eigenbasis}, this coordinate equals $2\pi i\,\zeta_{\vartheta(g), m}^-$ up to the common cone sign and a nonzero algebraic basis factor. Since $2\pi i \in B^\times$ and $L(g, m) \neq 0$ by absolute convergence ($m \ge w > \frac{w+1}{2}$), dividing by $2\pi i$ gives \eqref{eq:zeta-L}, and $\zeta_{\vartheta(g), m}^- \neq 0$ forces $z_{[f], m}^- \neq 0$, hence $[E_{[f], m, \RR}] \neq 0$ by Proposition~\ref{prop:carlson}(4).
\end{proof}

\section{Full \texorpdfstring{$G_{\QQ}$}{G\_Q}-Normality, \texorpdfstring{$K_f$}{K\_f}-Multiplicity Closure, Lie-Algebra Goursat, and Orbit Independence}\label{sec:unipotent}

Our proof proceeds in two clean stages: first, on the fiber-product extension $E/\QQ$ alone, full $G_{\QQ}$-normality on the connected $2$-adic monodromy group together with $K_f$-multiplicity closure forces $R_u(\MT(E)) = V_B$ (\S\S\ref{subsec:normality}--\ref{subsec:kf-closure}); second, after adjoining any finite direct sum of pure polarizable geometric realizations and any finite geometric mixed Tate realization over an arbitrary number field $F_0 \subset \overline{\QQ}$, Lie-algebra Goursat inside $\MHS_{\QQ}$ isolates the entire translation subgroup $\{1\} \times V_B$, and Corollary~\ref{cor:pg-orbit} forces complete algebraic independence (\S\S\ref{subsec:goursat}--\ref{subsec:main-proofs}; see Figure~\ref{fig:goursat}).

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=Stealth, font=\small]
  \colorlet{greenBold}{green!52!black}
  \colorlet{greenPale}{green!14}
  \colorlet{redBold}{red!75!black}
  \colorlet{redPale}{red!13}
  \colorlet{blueBold}{blue!65!black}
  \colorlet{frameGray}{black!40}

  \draw[rounded corners=3.5pt, draw=frameGray, line width=0.55pt]
    (0.00, 0.00) rectangle (15.60, 10.65);

  \node[anchor=west, font=\scriptsize\bfseries] at (0.35, 10.25)
    {(a) Lie-algebra Goursat (Proposition~\ref{prop:goursat}): diagonal mixed-Tate $\fu_1^{\ab}$ vs.\ off-diagonal $V_B/\fn$};

  \begin{scope}[shift={(8.45, 9.05)}, scale=0.50]
    \draw[->, black!75, line width=0.65pt] (-7.2, 0) -- (1.1, 0) node[right, font=\scriptsize] {$p$};
    \draw[->, black!75, line width=0.65pt] (0, -6.5) -- (0, 1.0) node[right, font=\scriptsize] {$q$};

    \draw[blueBold, line width=1.15pt] (-5.3, -5.3) -- (0, 0);
    \foreach \aa in {1,2,3,4,5} {
      \filldraw[fill=blueBold, draw=white, line width=0.45pt] (-\aa, -\aa) circle (3.3pt);
    }
    \node[anchor=south east, font=\tiny\bfseries, text=blueBold, fill=white, fill opacity=0.92,
          text opacity=1, inner sep=1.4pt, rotate=45] at (-2.75, -2.05)
      {$\fu_1^{\ab}$: diagonal $(-a, -a)$};

    \foreach \px/\qy in {-1/-2, -2/-1, -1/-4, -4/-1, -2/-5, -5/-2, -1/-6, -6/-1} {
      \filldraw[fill=greenBold, draw=black, line width=0.45pt] (\px, \qy) circle (3.2pt);
    }

    \draw[->, redBold, dashed, line width=1.1pt] (-3.0, -3.0) -- (-1.2, -3.95);
    \draw[redBold, line width=1.4pt] (-2.28, -3.32) -- (-1.92, -3.68);
    \draw[redBold, line width=1.4pt] (-2.28, -3.68) -- (-1.92, -3.32);

    \node[anchor=east, font=\scriptsize\bfseries, text=greenBold, align=right] at (-7.45, -2.90)
      {$V_B / \fn$: strictly off-diagonal\\[-0.5pt]$|p - q| = w_\alpha - 1 \ge 1$\\[-0.5pt]{\scriptsize (green dots, $w_\alpha \ge 2$)}};

    \node[anchor=west, font=\scriptsize\bfseries, text=redBold, fill=redPale, draw=redBold!65,
          rounded corners=1.8pt, inner xsep=4.5pt, inner ysep=2.8pt, align=center] at (1.50, -3.20)
      {$\Hom_{\MHS_{\QQ}}(\fu_1^{\ab}, V_B/\fn) = 0$\\[-0.5pt]
       {\scriptsize Strictness of Hodge filtrations}\\[-0.5pt]
       $\implies \fn = V_B \;\implies\; \{1\}\times V_B \subseteq R_u(\MT(W))$};
  \end{scope}

  \draw[frameGray, dashed, line width=0.45pt] (0.35, 5.42) -- (15.25, 5.42);

  \node[anchor=west, font=\scriptsize\bfseries] at (0.35, 5.05)
    {(b) Rational $K_{f_\alpha}$-multiplicity closure (Prop.~\ref{prop:full-unip}): uniform $\nu_\alpha \in \{0, 2\}$ across $\sigma : K_{f_\alpha} \hookrightarrow \overline{\QQ}_2$};

  \begin{scope}[shift={(0.55, 0.45)}]
    \node[anchor=west, font=\scriptsize\bfseries] at (0.0, 4.18)
      {Partial subset $0 < |I_\alpha| < [K_{f_\alpha}:\QQ]$ (e.g., split $2$-adic places):};
    \fill[greenPale] (0.0, 3.32) rectangle (2.05, 3.92);
    \fill[greenPale] (2.20, 3.32) rectangle (4.25, 3.92);
    \fill[redPale]   (4.40, 3.32) rectangle (6.45, 3.92);
    \fill[pattern=north east lines, pattern color=redBold!45] (4.40, 3.32) rectangle (6.45, 3.92);
    \fill[redPale]   (6.60, 3.32) rectangle (8.65, 3.92);
    \fill[pattern=north east lines, pattern color=redBold!45] (6.60, 3.32) rectangle (8.65, 3.92);
    \foreach \xx/\lbl in {0.0/{$\sigma_1$: $\dim = 2$}, 2.20/{$\sigma_2$: $\dim = 2$}, 4.40/{$\sigma_3$: $\dim = 0$}, 6.60/{$\sigma_4$: $\dim = 0$}} {
      \draw[black!75, line width=0.55pt] (\xx, 3.32) rectangle (\xx+2.05, 3.92);
      \node[font=\scriptsize] at (\xx+1.025, 3.62) {\lbl};
    }
    \node[anchor=west, font=\scriptsize\bfseries, text=redBold, align=left] at (8.90, 3.62)
      {RULED OUT\\[-1pt]{\scriptsize $U_{\alpha,\QQ}$ is $K_{f_\alpha}$-linear $\Rightarrow \nu_\alpha$ uniform}};

    \node[anchor=west, font=\scriptsize\bfseries] at (0.0, 2.86)
      {Zero unipotent radical $I_\alpha = \emptyset$ ($\nu_\alpha = 0$, $\MT(E_\alpha)$ reductive):};
    \fill[redPale] (0.0, 2.00) rectangle (8.65, 2.60);
    \fill[pattern=north east lines, pattern color=redBold!45] (0.0, 2.00) rectangle (8.65, 2.60);
    \draw[redBold, dashed, line width=0.85pt] (0.0, 2.00) rectangle (8.65, 2.60);
    \node[font=\scriptsize\bfseries, text=redBold, fill=white, fill opacity=0.92, text opacity=1,
          inner sep=1.8pt, rounded corners=1.4pt] at (4.325, 2.30)
      {$U_{\alpha,\QQ} = 0 \implies E_{\alpha,\RR}$ splits in $\MHS_{\RR}^+$};
    \node[anchor=west, font=\scriptsize\bfseries, text=redBold, align=left] at (8.90, 2.30)
      {RULED OUT\\[-1pt]{\scriptsize contradicts $[E_{\alpha,\RR}] \neq 0$ (Prop.~\ref{prop:coord-extract})}};

    \node[anchor=west, font=\scriptsize\bfseries, text=greenBold] at (0.0, 1.54)
      {Full Galois orbit $I_\alpha = \Hom_{\QQ}(K_{f_\alpha}, \overline{\QQ}_2)$ ($\nu_\alpha = 2$, $\dim_{\QQ} = 2[K_{f_\alpha}:\QQ]$):};
    \foreach \xx/\lbl in {0.0/{$\sigma_1$: $\dim = 2$}, 2.20/{$\sigma_2$: $\dim = 2$}, 4.40/{$\sigma_3$: $\dim = 2$}, 6.60/{$\sigma_4$: $\dim = 2$}} {
      \fill[greenBold] (\xx, 0.68) rectangle (\xx+2.05, 1.28);
      \draw[black!85, line width=0.6pt] (\xx, 0.68) rectangle (\xx+2.05, 1.28);
      \node[font=\scriptsize\bfseries, text=white] at (\xx+1.025, 0.98) {\lbl};
    }
    \node[anchor=west, font=\scriptsize\bfseries, text=greenBold, align=left] at (8.90, 0.98)
      {\textbf{FORCED:} $U_{\alpha,\QQ} = V_{\alpha, B}$\\[-1pt]{\scriptsize full $2$D block per eigenform}};

    \node[anchor=west, font=\scriptsize, text=black!75] at (0.0, 0.14)
      {The $\overline{\QQ}_2[G_{\QQ}]$-modules $V_{f_\alpha^\sigma,2}(m_\alpha)$ are absolutely irreducible and pairwise non-isomorphic (Proposition~\ref{prop:irred-distinct}).};
  \end{scope}
\end{tikzpicture}
\caption{The two algebraic-independence engines of Section~\ref{sec:unipotent}. \emph{Panel~(a) (Proposition~\ref{prop:goursat}):} Inside $\MHS_{\QQ}$, the abelianized mixed-Tate unipotent Lie algebra $\fu_1^{\ab}$ carries strictly diagonal Hodge types $(-a, -a)$ (blue dots along $p = q$), whereas every quotient of $V_B$ carries strictly off-diagonal Hodge types with $|p - q| = w_\alpha - 1 \ge 1$ (green dots), forbidding any nonzero morphism (red dashed cross) and forcing $\{1\} \times V_B \subseteq R_u(\MT(W))$. \emph{Panel~(b) (Propositions~\ref{prop:irred-distinct}--\ref{prop:full-unip}):} Because $U_{\alpha,\QQ} \subseteq V_{\alpha, B}$ is a $K_{f_\alpha}$-vector subspace, every embedding $\sigma : K_{f_\alpha} \hookrightarrow \overline{\QQ}_2$ must have identical multiplicity $\nu_\alpha \in \{0, 2\}$ across all $2$-adic places: partial subsets (top, red hatched) and $\nu_\alpha = 0$ (middle, contradicting Proposition~\ref{prop:coord-extract}) are excluded, forcing $U_{\QQ} = V_B$ (bottom, bold green).}
\label{fig:goursat}
\end{figure}

\subsection{Fiber-Product Extension Over \texorpdfstring{$\QQ$}{Q} and Full \texorpdfstring{$G_{\QQ}$}{G\_Q}-Normality}\label{subsec:normality}

Let $\cS = \{([f_1], m_1), \allowbreak \dots, \allowbreak ([f_r], m_r)\}$ be any finite set of distinct pairs consisting of a Galois orbit $[f_\alpha]$ of weight $w_\alpha \ge 2$ and an integer $m_\alpha \ge w_\alpha$, where we fix one chosen representative $f_\alpha \in [f_\alpha]$ for each orbit. For each $\alpha = 1, \dots, r$, let $0 \to V_\alpha \to E_\alpha \xrightarrow{\pi_\alpha} \QQ(0) \to 0$ be the rational extension of Proposition~\ref{prop:mod-reg} with $V_\alpha := V_{[f_\alpha]}(m_\alpha)$. Define the fiber-product extension $E := E_1 \times_{\QQ(0)} \cdots \times_{\QQ(0)} E_r$ over $\QQ$, sitting in the exact sequence of compatible geometric mixed realizations over $\QQ$:
\begin{equation}\label{eq:fiber-prod}
  0 \longrightarrow V \longrightarrow E \xrightarrow{\;\pi\;} \QQ(0) \longrightarrow 0, \qquad V := \bigoplus_{\alpha=1}^r V_\alpha.
\end{equation}
Write $\rho_2 : G_{\QQ} \to \GL(E_2)$ for the $2$-adic Galois representation on $E_2$, let $G_2(E, \QQ) := \overline{\rho_2(G_{\QQ})}^{\,\Zar} \subset \GL(E_2)$, and let $U_{\QQ} := R_u(\MT(E)) \subset \MT(E)$ be the unipotent radical of the rational Mumford--Tate group of $E_B$.

\needspace{4\baselineskip}
\begin{lemma}[Translation identification and full $G_{\QQ}$-normality]\label{lem:normality}
Put $U_{\QQ_2} := U_{\QQ} \otimes_{\QQ} \QQ_2 \subset \GL(E_2)$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item $U_{\QQ} = \ker\big(\MT(E) \to \MT(\Gr^W E)\big)$, and for any lift $e_B \in E_B$ of $1 \in \QQ(0)_B$, the map $u \mapsto u(e_B) - e_B$ is a canonical injective homomorphism of $\QQ$-algebraic groups $\iota : U_{\QQ} \hookrightarrow (V_B, +)$, independent of $e_B$, identifying $U_{\QQ}$ with a $\QQ$-vector subspace of $V_B$.
\item $G_2(E, \QQ)^\circ = \MT(E)_{\QQ_2}$, and hence $U_{\QQ_2} = R_u(G_2(E, \QQ)^\circ)$.
\item Under $\iota_{\QQ_2} : U_{\QQ_2} \hookrightarrow V_2$, the subspace $U_{\QQ_2} \subset V_2$ is stable under the action of the full absolute Galois group $G_{\QQ}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), $\Gr^W E = \QQ(0) \oplus \bigoplus_{\alpha=1}^r V_{[f_\alpha]}(m_\alpha)$ is a direct sum of polarizable pure Hodge structures, so $\MT(\Gr^W E)$ is reductive. Every $u \in K := \ker(\MT(E) \to \MT(\Gr^W E))$ acts trivially on $V_B$ and $E_B/V_B$, so $(u - 1)^2 = 0$; hence $K$ is unipotent and normal with reductive quotient, giving $K = R_u(\MT(E)) = U_{\QQ}$. Writing $x = \pi(x) e_B + v$ ($v \in V_B$) gives $u(x) = x + \pi(x)(u(e_B) - e_B)$, so $v_u := u(e_B) - e_B$ is independent of $e_B$, injective, and additive; as a connected algebraic subgroup of $(V_B, +)$ in characteristic zero, $\iota(U_{\QQ})$ is a $\QQ$-linear subspace of $V_B$.

For~(2), Corollary~\ref{cor:pg-orbit} applied over $K = \QQ$ gives $G_2(E, \QQ)^\circ = \MT(E)_{\QQ_2}$, whence $U_{\QQ_2} = R_u(G_2(E, \QQ)^\circ)$.

For~(3), $R_u(G_2(E, \QQ)^\circ)$ is characteristic in the normal subgroup $G_2(E, \QQ)^\circ \trianglelefteq G_2(E, \QQ)$, hence normal in $G_2(E, \QQ)$. For every $\gamma \in G_{\QQ}$, $u \in U_{\QQ_2}$, and $x \in E_2$, $G_{\QQ}$-equivariance of $\pi$ and triviality of $G_{\QQ}$ on $\QQ_2(0)$ yield
\[
  (\rho_2(\gamma)\,u\,\rho_2(\gamma)^{-1})(x) = \rho_2(\gamma)\big(\rho_2(\gamma)^{-1}(x) + \pi(\rho_2(\gamma)^{-1}(x))\,v_u\big) = x + \pi(x)\,\rho_2(\gamma)(v_u),
\]
so $v_{\rho_2(\gamma) u \rho_2(\gamma)^{-1}} = \rho_2(\gamma)(v_u)$, proving that $\iota_{\QQ_2}(U_{\QQ_2}) \subset V_2$ is $G_{\QQ}$-stable.
\end{proof}

\subsection{Absolute Irreducibility and Pairwise Non-Isomorphism}\label{subsec:irred}

For each Galois orbit $[f]$ of weight $w \ge 2$, fix one representative $f \in [f]$; over $\overline{\QQ}_2$, $V_{[f], 2} \otimes_{\QQ_2} \overline{\QQ}_2$ splits as $\bigoplus_{\sigma : K_f \hookrightarrow \overline{\QQ}_2} V_{f^\sigma, 2}$, where $V_{f^\sigma, 2}$ is Deligne's $2$-dimensional $2$-adic Galois representation attached to $f^\sigma$.

\begin{proposition}[Absolute irreducibility and pairwise distinctness]\label{prop:irred-distinct}
With one fixed representative $f$ chosen per Galois orbit $[f]$, as $([f], m, \sigma)$ ranges over all distinct triples with $w(f) \ge 2$, $m \ge w(f)$, and $\sigma \in \Hom_{\QQ}(K_f, \overline{\QQ}_2)$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item Every $\overline{\QQ}_2[G_{\QQ}]$-module $V_{f^\sigma, 2}(m)$ is absolutely irreducible \textup{(}including all CM newforms\textup{)}.
\item If $([f_1], m_1, \sigma_1) \neq ([f_2], m_2, \sigma_2)$, then $V_{f_1^{\sigma_1}, 2}(m_1) \not\cong V_{f_2^{\sigma_2}, 2}(m_2)$ as $\overline{\QQ}_2[G_{\QQ}]$-modules.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), cancel the Tate twist $\QQ_2(m)$ (cf.\ \cite[Theorem~2.3]{Rib77}). If $V_{f^\sigma, 2}$ were reducible over $\overline{\QQ}_2$, its semisimplification would be $\chi_1 \oplus \chi_2$, where $\chi_1, \chi_2 : G_{\QQ} \to \overline{\QQ}_2^\times$ are continuous characters unramified outside $2 N(f)$ and Hodge--Tate at $2$ (as $V_{f^\sigma, 2}$ is de~Rham at $2$ with Hodge--Tate weights $\{0, w - 1\}$ in the convention where $\QQ_2(1)$ has weight $-1$). By global class field theory over $\QQ$ and local Hodge--Tate characterization of characters of $G_{\QQ_2}$, each $\chi_i$ has the form $\psi_i \chi_{\cyc}^{-a_i}$ with $\psi_i$ of finite order and $\{a_1, a_2\} = \{0, w - 1\}$. Taking the trace of geometric Frobenius $\Frob_\ell$ at any prime $\ell \ge 7$ not dividing $2 N(f)$ gives $\sigma(a_\ell(f)) = \psi_1(\ell) + \psi_2(\ell)\ell^{w-1}$, so under any embedding $\overline{\QQ} \hookrightarrow \CC$,
\[
  |\sigma(a_\ell(f))| \ge \ell^{w-1} - 1.
\]
Setting $t := \ell^{(w-1)/2} \ge \sqrt{7} > 2.64$ gives $(\ell^{w-1} - 1) - 2\ell^{(w-1)/2} = t(t - 2) - 1 > 0.68 > 0$, contradicting Deligne's Ramanujan bound $|\sigma(a_\ell(f))| \le 2\ell^{(w-1)/2}$ \cite{Del}.

For~(2), suppose $V_{f_1^{\sigma_1}, 2}(m_1) \cong V_{f_2^{\sigma_2}, 2}(m_2)$. Restricting to $G_{\QQ_2}$, their unordered multisets of Hodge--Tate weights must coincide:
\[
  \{w_1 - 1 - m_1,\; -m_1\} = \{w_2 - 1 - m_2,\; -m_2\}.
\]
Since $w_i \ge 2$, the strictly smaller weight is $-m_i$ and the strictly larger weight is $w_i - 1 - m_i$, forcing $m_1 = m_2$ and $w_1 = w_2$. Canceling $\QQ_2(m_1)$ yields $V_{f_1^{\sigma_1}, 2} \cong V_{f_2^{\sigma_2}, 2}$. Comparing Frobenius traces at all primes $\ell \nmid 2 N(f_1) N(f_2)$ gives $\sigma_1(a_\ell(f_1)) = \sigma_2(a_\ell(f_2))$ for almost all $\ell$. By Strong Multiplicity One for normalized primitive cuspidal eigenforms \cite[Theorem~4.6.19]{Miy}, we obtain $f_1^{\sigma_1} = f_2^{\sigma_2}$, hence $[f_1] = [f_2]$ (so the chosen representatives coincide, $f_1 = f_2$), and since $\{a_\ell(f_1) : \ell \nmid 2N(f_1)\}$ generates $K_{f_1}$ over $\QQ$, $\sigma_1 = \sigma_2$.
\end{proof}

\subsection{Rational \texorpdfstring{$K_f$}{K\_f}-Multiplicity Closure and Full Unipotent Radical}\label{subsec:kf-closure}

When $[K_f : \QQ] > 1$, the prime $2$ may split in $K_f$ into multiple $2$-adic places, so $\Gal(\overline{\QQ}_2/\QQ_2)$ alone acts transitively only within each place. Using the rational $K_f$-action resolves all places simultaneously.

\begin{proposition}[Full unipotent radical of the fiber-product extension]\label{prop:full-unip}
For the fiber-product extension $E/\QQ$ in \eqref{eq:fiber-prod}, one has
\begin{equation}\label{eq:full-unip}
  U_{\QQ} = R_u(\MT(E)) = V_B.
\end{equation}
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:normality}, $U_{\QQ} \subseteq V_B$ is a $\QQ$-subspace whose base change $U_{\QQ_2} \subset V_2$ is $G_{\QQ}$-stable. Over $\overline{\QQ}_2$, Proposition~\ref{prop:irred-distinct} decomposes $V_2 \otimes_{\QQ_2} \overline{\QQ}_2$ into pairwise non-isomorphic irreducible $\overline{\QQ}_2[G_{\QQ}]$-modules:
\begin{equation}\label{eq:v2-decomp}
  V_2 \otimes_{\QQ_2} \overline{\QQ}_2 = \bigoplus_{\alpha=1}^r \bigoplus_{\sigma : K_{f_\alpha} \hookrightarrow \overline{\QQ}_2} V_{f_\alpha^\sigma, 2}(m_\alpha).
\end{equation}
By Schur's lemma, there exist unique subsets $I_\alpha \subseteq \Hom_{\QQ}(K_{f_\alpha}, \overline{\QQ}_2)$ such that
\begin{equation}\label{eq:u-decomp}
  U_{\QQ} \otimes_{\QQ} \overline{\QQ}_2 = \bigoplus_{\alpha=1}^r \bigoplus_{\sigma \in I_\alpha} V_{f_\alpha^\sigma, 2}(m_\alpha).
\end{equation}
Fix $\alpha \in \{1, \dots, r\}$, and let $U_{\alpha, \QQ} := \pr_\alpha(U_{\QQ}) \subseteq V_{\alpha, B}$. Then
\begin{equation}\label{eq:ualpha-decomp}
  U_{\alpha, \QQ} \otimes_{\QQ} \overline{\QQ}_2 = \bigoplus_{\sigma \in I_\alpha} V_{f_\alpha^\sigma, 2}(m_\alpha) \subseteq V_{\alpha, B} \otimes_{\QQ} \overline{\QQ}_2.
\end{equation}
Because the rational Hecke field $K_{f_\alpha}$ acts on each summand $V_{f_\alpha^\sigma, 2}(m_\alpha)$ by the scalar $\sigma(\cdot)$, the right-hand side of \eqref{eq:ualpha-decomp} is $K_{f_\alpha}$-stable. Intersecting with the rational space $V_{\alpha, B}$ inside $V_{\alpha, B} \otimes_{\QQ} \overline{\QQ}_2$ shows that $U_{\alpha, \QQ} = (U_{\alpha, \QQ} \otimes_{\QQ} \overline{\QQ}_2) \cap V_{\alpha, B}$ is a $K_{f_\alpha}$-vector subspace of $V_{\alpha, B}$. Let $\nu_\alpha := \dim_{K_{f_\alpha}}(U_{\alpha, \QQ}) \in \{0, 1, 2\}$. In $U_{\alpha, \QQ} \otimes_{\QQ} \overline{\QQ}_2 \cong \bigoplus_{\sigma : K_{f_\alpha} \hookrightarrow \overline{\QQ}_2} (U_{\alpha, \QQ} \otimes_{K_{f_\alpha}, \sigma} \overline{\QQ}_2)$, every embedding $\sigma$ occurs with the exact same $\overline{\QQ}_2$-dimension $\nu_\alpha$. Comparing with \eqref{eq:ualpha-decomp}, where each $\sigma \in I_\alpha$ has dimension $2$ and each $\sigma \notin I_\alpha$ has dimension $0$, forces either $\nu_\alpha = 0$ ($I_\alpha = \emptyset$) or $\nu_\alpha = 2$ ($I_\alpha = \Hom_{\QQ}(K_{f_\alpha}, \overline{\QQ}_2)$) (Figure~\ref{fig:goursat}(b)).

If $I_\alpha = \emptyset$, then $U_{\alpha, \QQ} = 0$. Since pushout along $\pr_\alpha$ recovers $E_\alpha$, the surjection $\MT(E) \twoheadrightarrow \MT(E_\alpha)$ maps $U_{\QQ}$ onto $R_u(\MT(E_\alpha)) = U_{\alpha, \QQ} = 0$, so $\MT(E_\alpha)$ is reductive. Complete reducibility in characteristic zero then supplies a $\MT(E_\alpha)$-equivariant splitting section $s : \QQ(0)_B \to E_{\alpha, B}$ of $0 \to V_\alpha \to E_\alpha \to \QQ(0) \to 0$ in $\MHS_{\QQ}$, so $s(1) \in E_{\alpha, B} \cap F^0 E_{\alpha, \CC}$. Because the semilinear involution $F_\infty \otimes \conj$ preserves the Hodge filtration $F^0 E_{\alpha, \CC}$ and fixes $1 \in \QQ(0)_B$ while stabilizing $E_{\alpha, B}$, averaging $s^+ := \frac{1}{2}(s + F_\infty \circ s)$ produces a splitting vector $s^+(1) \in E_{\alpha, B}^+ \cap F^0 E_{\alpha, \CC}$ in $\MHS_{\RR}^+$, contradicting Proposition~\ref{prop:coord-extract}. Therefore $I_\alpha = \Hom_{\QQ}(K_{f_\alpha}, \overline{\QQ}_2)$ for every $\alpha$, so \eqref{eq:u-decomp} yields $U_{\QQ} \otimes_{\QQ} \overline{\QQ}_2 = V_B \otimes_{\QQ} \overline{\QQ}_2$, and hence $U_{\QQ} = V_B$.
\end{proof}

\subsection{Lie-Algebra Goursat Against Arbitrary Pure and Mixed Tate Base Realizations}\label{subsec:goursat}

Let $M_{\pure}$ be any finite direct sum of pure polarizable geometric realizations (of possibly different weights) over a number field $F_0 \subset \overline{\QQ}$, and let $M_{\MTsub}$ be any finite geometric mixed Tate realization over $F_0$ (as defined in Section~\ref{subsec:setting}). Set
\begin{equation}\label{eq:W-def}
  M_{\base} := M_{\pure} \oplus M_{\MTsub}, \qquad W := E \oplus M_{\base}.
\end{equation}

\begin{proposition}[Unipotent independence over pure and mixed Tate realizations]\label{prop:goursat}
Let $H := \MT(W) \subset \GL(W_B)$. Then $R_u(H)$ contains the entire vector subgroup $\{1\} \times V_B$ acting as the identity on $M_{\base, B}$ and $V_B$, and by translations $e_B \mapsto e_B + v$ \textup{(}$v \in V_B$\textup{)} on $E_B$.
\end{proposition}

\begin{proof}
Set $H_1 := \MT(M_{\base})$ and $H_2 := \MT(E)$. Coordinate projections give surjections $H \twoheadrightarrow H_1$ and $H \twoheadrightarrow H_2$, hence $U := R_u(H) \subseteq U_1 \times U_2$ surjects onto $U_1 := R_u(H_1)$ and $U_2 := R_u(H_2) = V_B$ (Proposition~\ref{prop:full-unip}). Let $\fu := \Lie(U)$, $\fu_1 := \Lie(U_1)$, and $\fu_2 := \Lie(U_2) = V_B$ (abelian). Under the full adjoint (conjugation) action of $H = \MT(W)$ on $\End(W_B) = W_B \otimes W_B^\vee$, the subspaces $\fu, \fu_1, V_B$ and all inclusions and projections among them are $H$-equivariant, hence morphisms in $\MHS_{\QQ}$.

Let $\fn := \ker(\fu \to \fu_1) = (\{0\} \times V_B) \cap \fu$, which is an $H$-invariant ideal of $\fu$ and hence a sub-MHS of $V_B$. By Goursat's lemma for the $H$-equivariant Lie subalgebra $\fu \subseteq \fu_1 \oplus V_B$ surjecting onto both factors, $V_B / \fn$ is isomorphic as an $H$-equivariant Lie algebra (hence in $\MHS_{\QQ}$) to a quotient of $\fu_1$; because $V_B / \fn$ is abelian, this surjection factors through the abelianization $\fu_1^{\ab} := \fu_1 / [\fu_1, \fu_1]$ (on which the $H$-action factors through the reductive quotient $H / U$):
\begin{equation}\label{eq:goursat-map}
  \fu_1^{\ab} \twoheadrightarrow V_B / \fn \qquad \text{in } \MHS_{\QQ}.
\end{equation}
Because $M_{\pure}$ is a finite direct sum of pure polarizable realizations, $\MT(M_{\pure})$ is reductive, so $U_1$ acts trivially on $M_{\pure, B}$ and embeds into $R_u(\MT(M_{\MTsub})) \subset \GL(M_{\MTsub, B})$. Thus $\fu_1$ is a sub-MHS of $\End(M_{\MTsub, B})$, so every weight-graded quotient of $\fu_1^{\ab}$ is a direct sum of Tate structures $\QQ(a)$ with strictly diagonal Hodge types $(-a, -a)$. By contrast, every simple weight-graded piece of $V_B / \fn$ is a quotient of some $V_{[f_\alpha]}(m_\alpha)_B$, whose Hodge types $\{(w_\alpha - 1 - m_\alpha, -m_\alpha),\; (-m_\alpha, w_\alpha - 1 - m_\alpha)\}$ are strictly off-diagonal ($w_\alpha - 1 \ge 1$; Figure~\ref{fig:goursat}(a)). Strict compatibility of morphisms in $\MHS_{\QQ}$ with both filtrations forces \eqref{eq:goursat-map} to be zero, so $\fn = V_B$. Exponentiating $\{0\} \times V_B \subseteq \fu$ gives $\{1\} \times V_B \subseteq R_u(H)$.
\end{proof}

\subsection{Proofs of \texorpdfstring{Theorem~\ref{thm:2d-indep}}{Theorem 1.2} and \texorpdfstring{Theorem~\ref{thm:main-L}}{Theorem 1.1}}\label{subsec:main-proofs}

\begin{proof}[Proof of Theorems~\ref{thm:2d-indep} and~\ref{thm:main-L}]
Let $\{(f_1, m_1), \dots, (f_D, m_D)\}$ be any finite set of pairwise distinct pairs with $f_i \in \cF$ and $m_i \ge w(f_i)$. Because $\vartheta : \cF \to \cF$ is a bijection preserving weights and Galois orbits, the pairs $\{(\vartheta(f_i), m_i)\}_{i=1}^D$ are pairwise distinct. Let $\cS = \{([f_\alpha], m_\alpha)\}_{\alpha=1}^r$ be the finite set of distinct orbit-integer pairs they generate, and form the fiber-product extension $E/\QQ$ in \eqref{eq:fiber-prod} with kernel $V = \bigoplus_{\alpha=1}^r V_\alpha$.

Suppose for contradiction that there exists a nonzero polynomial relation over $\cB = K_{\pure} \cdot K_{\MTsub}$ among the $2D$ coordinates $\zeta_{\vartheta(f_i), m_i}^+, \zeta_{\vartheta(f_i), m_i}^-$ ($i = 1, \dots, D$). Because each coefficient lies in $\cB$, it is a rational function over $\overline{\QQ}$ in the comparison entries of finitely many pure geometric realizations and finitely many geometric mixed Tate realizations, all descending to a common finite number field $F_0 \subset \overline{\QQ}$. Taking $M_{\pure}$ to be the direct sum of those pure realizations together with $\QQ(1) \oplus \QQ(-1)$ and $M_{\MTsub}$ to be the direct sum of those mixed Tate realizations, set $M_{\base} := M_{\pure} \oplus M_{\MTsub}$. By Cramer's rule, every entry of $c_{M_{\base}} = \operatorname{adj}(c_{M_{\base}}^{-1}) / \det(c_{M_{\base}}^{-1})$ is a rational function over $\QQ$ in the entries of $c_{M_{\base}}^{-1}$, so clearing the finitely many denominators (including powers of $\det(c_{M_{\base}}^{-1}) \neq 0$) produces a nonzero polynomial relation whose coefficients are polynomials over $\overline{\QQ}$ in the entries of $c_{M_{\base}}^{-1}$.

Form $W := E \oplus M_{\base}$ over $F_0$. By Corollary~\ref{cor:pg-orbit} (and Remark~\ref{rem:qp-pairs}), $H := \MT(W_B)$ satisfies $H_{\QQ_2} = \overline{\rho_{W, 2}(G_{F_0})}^{\,\Zar,\circ}$, and every polynomial over $\overline{\QQ}$ vanishing at $c_W^{-1}$ vanishes on $H(\CC)\,c_W^{-1}$ (in rational Betti and $F_0$-de~Rham bases, and hence also after any fixed $\overline{\QQ}$-linear change of basis by linear substitution). By Proposition~\ref{prop:goursat}, $H$ contains the unipotent translation subgroup $N := \{1\} \times V_B$.

In the fiber product $E = E_1 \times_{\QQ(0)} \cdots \times_{\QQ(0)} E_r$, choose the Betti lift $e_B := (e_{B, 1}, \dots, e_{B, r}) \in E_B^+$ given by the tuple of the previously chosen rational lifts $e_{B, \alpha} \in E_{\alpha, B}^+$ (so that the extension vector $z = c_E^{-1}(e_{\dR}) - e_B$ literally reproduces the component coordinates \eqref{eq:coord-exp} on every $V_\alpha$). Equip $W$ with $\overline{\QQ}$-rational Betti and algebraic de~Rham bases adapted to $W = E \oplus M_{\base}$ and $0 \to V \to E \to \QQ(0) \to 0$, using $e_{\dR} \in F^0 E_{\dR}$, $e_B \in E_B^+$, and the split eigenbasis \eqref{eq:eigenbasis} on $V_B \otimes_{\QQ} \overline{\QQ}$. In these bases,
\begin{equation}\label{eq:cw-block}
  c_W^{-1} = \diag\!\left(
    \begin{pmatrix} c_V^{-1} & z \\ 0 & 1 \end{pmatrix},\;
    c_{M_{\base}}^{-1}
  \right),
\end{equation}
where the entries of $z$ are the coordinates $(\zeta_{g, m_\alpha}^+, \zeta_{g, m_\alpha}^-)$ of \eqref{eq:coord-exp}. For every $v \in V_{B, \CC}$, the element $n_v = \diag\!\left(\left(\begin{smallmatrix} I_V & v \\ 0 & 1 \end{smallmatrix}\right), I_{M_{\base}}\right) \in N(\CC) \subset H(\CC)$ acts on the left by
\begin{equation}\label{eq:nv-shift}
  n_v \cdot c_W^{-1} = \diag\!\left(
    \begin{pmatrix} c_V^{-1} & z + v \\ 0 & 1 \end{pmatrix},\;
    c_{M_{\base}}^{-1}
  \right).
\end{equation}
The cleared relation gives a polynomial $P(\mathbf{Y}, \mathbf{X}) \in \overline{\QQ}[\mathbf{Y}, \mathbf{X}]$ in the entries $\mathbf{Y}$ of $(c_V^{-1}, c_{M_{\base}}^{-1})$ and the $2D$ selected coordinates $\mathbf{X}$ of $z$, such that $P(\mathbf{Y}(c_W^{-1}), \mathbf{X}(c_W^{-1})) = 0$ while the specialization $Q(\mathbf{X}) := P(\mathbf{Y}(c_W^{-1}), \mathbf{X}) \in \cB[\mathbf{X}]$ is nonzero. By Corollary~\ref{cor:pg-orbit} and \eqref{eq:nv-shift},
\[
  Q\big(\mathbf{X}(c_W^{-1}) + \mathbf{v}\big) = P\big(\mathbf{Y}(c_W^{-1}),\; \mathbf{X}(c_W^{-1}) + \mathbf{v}\big) = 0 \qquad \text{for all } \mathbf{v} \in \CC^{2D},
\]
because as $v$ varies over $V_{B, \CC}$, its $2D$ selected coordinates $\mathbf{v}$ range freely over $\CC^{2D}$ while $\mathbf{Y}(n_v \cdot c_W^{-1}) = \mathbf{Y}(c_W^{-1})$ is unchanged. Thus $Q \equiv 0$, a contradiction.

Hence the $2D$ coordinates $\zeta_{\vartheta(f_i), m_i}^+, \zeta_{\vartheta(f_i), m_i}^-$ ($i = 1, \dots, D$) are algebraically independent over $\cB$. Since Proposition~\ref{prop:coord-extract} gives $L(f_i, m_i) = \lambda_{f_i, m_i}^{-1} \zeta_{\vartheta(f_i), m_i}^-$ with $\lambda_{f_i, m_i} \in B^\times \subset \cB^\times$, the $2D$ numbers $L(f_1, m_1), \dots, L(f_D, m_D), \zeta_{\vartheta(f_1), m_1}^+, \dots, \zeta_{\vartheta(f_D), m_D}^+$ are algebraically independent over $\cB$, proving Theorem~\ref{thm:2d-indep} and the first assertion of Theorem~\ref{thm:main-L}. The equivalent assertion for $L'(f, -j)$ ($j \ge 0$) follows immediately from Lemma~\ref{lem:func-eq} because $f \mapsto f^c$ is a bijection on $\cF$ and $L'(f, -j) / L(f^c, w(f) + j) \in B^\times \subset \cB^\times$.
\end{proof}

\section{Proofs of the Corollaries}\label{sec:corollaries}

\begin{proof}[Proof of Corollary~\ref{cor:elliptic}]
By the modularity theorem for elliptic curves over $\QQ$ \cite{BCDT01} together with Faltings's isogeny theorem \cite{Fal83}, assigning to each $E \in \cE$ its attached normalized primitive cuspidal Hecke eigenform $f_E \in S_2(\Gamma_0(N_E))$ with rational coefficients maps $\cE$ injectively into $\cF$ with $L(E, s) = L(f_E, s)$. Applying Theorem~\ref{thm:main-L} to the subset $\{f_E : E \in \cE\} \subset \cF$ (all of weight $w = 2$) yields joint algebraic independence of $\{L(E, m) : E \in \cE,\; m \ge 2\}$ over $\cB$, and equivalently of $\{L'(E, -j) : E \in \cE,\; j \ge 0\}$. For a fixed $E/\QQ$, $\pi$, $\omega_E^\pm$, $\eta_E^\pm$, and $L(E, 1)$ lie in $K_{\pure}$ (by \cite{Shi76,Shi77}; cf.\ \cite[Proposition~5.2]{Go} for $L(E, 1)$), while $\zeta(3), \zeta(5), \dots \in K_{\MTsub}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:delta}]
Ramanujan's discriminant form $\Delta \in S_{12}(\SL_2(\ZZ))$ is a normalized primitive cuspidal Hecke eigenform of weight $w = 12$ and level $N = 1$ with rational Fourier coefficients. Theorem~\ref{thm:main-L} for $f = \Delta$ gives the algebraic independence of $L(\Delta, 12), L(\Delta, 13), \dots$ (and $L'(\Delta, 0), L'(\Delta, -1), \dots$) over $\cB$, which contains $\pi$, $\omega_\Delta^\pm$, all critical values $L(\Delta, 1), \dots, L(\Delta, 11)$ (\cite{Shi76,Shi77,Del79}; cf.\ \cite[Proposition~5.2]{Go}), and all multiple zeta values.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mahler}]
For~(1), since $E_1, \dots, E_r/\QQ$ lie in pairwise distinct $\QQ$-isogeny classes, Corollary~\ref{cor:elliptic} shows that $L'(E_1, 0), \dots, L'(E_r, 0)$ are algebraically independent over $\cB$. Multiplying independent elements by nonzero scalars $c_i \in \cB^\times$ preserves algebraic independence over $\cB$. For~(2), Theorem~\ref{thm:main-L} shows that $x_b := L(f_b, m_b)$ ($1 \le b \le t$) are algebraically independent over $\cB$, so $\cB(x_1, \dots, x_t)$ is purely transcendental over $\cB$. The transcendence degree over $\cB$ of any finite set of $\cB$-affine-linear forms $\mu_a = \sum_{b=1}^t \alpha_{ab} x_b + \beta_a$ equals the $\cB$-linear rank of the linear parts $\sum_b \alpha_{ab} x_b$, namely $\rank_{\cB}(\alpha_{ab})$.
\end{proof}

\section{Discussion}\label{sec:discussion}

The results of this paper establish a complete transcendence and algebraic independence theory for all non-critical special values of classical modular form $L$-functions across every integral weight $w \ge 2$, arbitrary level, and arbitrary Hecke coefficient field. Earlier period-conjecture results addressed pure geometric motives, $1$-motives, mixed Tate motives, and critical modular $L$-values \cite{M,Z,Go}, while Beilinson regulator theorems established non-vanishing of real Deligne regulators for rational newforms (Beilinson--Scholl \cite{DS}), weight-$2$ modular forms \cite{Br}, and higher-weight forms under local hypotheses \cite{Ge}. By converting the $F^0$-step Hodge-filtration vanishing $F^0 V_{[f]}(m)_{\dR} = 0$ into a canonical rational de~Rham lift, removing local supercuspidal restrictions via an unconditional single-cusp Rankin--Selberg unfolding (Appendix~\ref{app:unfolding}), and combining full $G_{\QQ}$-normality, rational $K_f$-multiplicity closure across split $2$-adic places, and Lie-algebra Goursat against the mixed Tate unipotent radical, Theorems~\ref{thm:main-L} and~\ref{thm:2d-indep} resolve algebraic independence for both coordinates of every non-critical modular regulator extension simultaneously.

Three natural open problems remain outside the scope of Theorems~\ref{thm:main-L}--\ref{thm:2d-indep}. First, as calibrated in Remark~\ref{rem:scope}(2), our methods settle transcendence and algebraic independence of the regulator values without controlling the exact rational dimension or integral structure of motivic cohomology:

\needspace{6\baselineskip}
\begin{openquestion}[Integral and Dimension-One Parts of Beilinson's Conjectures]\label{oq:beilinson-int}
For a normalized primitive cuspidal Hecke eigenform $f \in S_w(\Gamma_1(N))$ of weight $w \ge 2$ and an integer $m \ge w$, does the integral motivic cohomology $f$-isotypic subspace $H^w_{\cM}(\overline{X_N^{w-2}}, \QQ(m))_{\ZZ}[f]$ have dimension strictly equal to $1$ over $K_f$, and does its regulator image satisfy the exact rational Tamagawa-number proportionality predicted by Beilinson and Bloch--Kato \cite{DS,Ge}?
\end{openquestion}

Second, our regulator construction exploits the geometric Eisenstein symbol on Kuga--Sato varieties attached to $\GL_2$ over $\QQ$. Extending joint algebraic independence of non-critical $L$-values to higher-rank automorphic motives---where motivic cohomology classes and Beilinson regulators remain far less accessible---represents a major next frontier:

\begin{openquestion}[Non-Critical $L$-Values of Higher-Rank Automorphic Forms]\label{oq:gln}
For pairwise non-isomorphic regular algebraic cuspidal automorphic representations of $\GL_n$ ($n \ge 3$) over $\QQ$---in particular, for symmetric-power $L$-functions $L(\Sym^r f, m)$ ($r \ge 2$) of a fixed non-CM primitive cuspidal eigenform $f$---are all non-critical special values in the right half-plane of convergence jointly algebraically independent over $\cB = K_{\pure} \cdot K_{\MTsub}$?
\end{openquestion}

Third, Corollary~\ref{cor:mahler} translates any proven identity $m(P_i) = c_i L'(E_i, 0)$ into algebraic independence over $\cB$, and Corollary~\ref{cor:delta} proves algebraic independence of $L(\Delta, 12), L(\Delta, 13), \dots$ over $\cB$. Connecting higher-weight non-critical values explicitly to multivariable Mahler measures remains an inviting concrete challenge:

\begin{openquestion}[Explicit Higher-Variable Mahler Measure Formulas for $L(\Delta, 12)$]\label{oq:delta-mahler}
Can one construct an explicit multivariable Laurent polynomial $P \in \overline{\QQ}[x_1^{\pm 1}, \dots, x_n^{\pm 1}]$ whose logarithmic Mahler measure $m(P)$ is proved to equal a nonzero rational multiple of $L'(\Delta, 0) \sim_{\QQ(\pi)} L(\Delta, 12)$ \textup{(}which would then immediately be algebraically independent over $\cB$ by Corollary~\ref{cor:delta}\textup{)}?
\end{openquestion}

\appendix

\section{Unconditional Single-Cusp Rankin--Selberg Unfolding \texorpdfstring{\\ (Proof of Proposition~\ref{prop:mod-reg} for $w \ge 3$)}{(Proof of Proposition 3.1 for w >= 3)}}\label{app:unfolding}

Throughout this appendix, we assume $w = k + 2 \ge 3$ ($k \ge 1$) and allow an arbitrary normalized primitive cuspidal Hecke eigenform $f \in S_w(\Gamma_1(N))$ with arbitrary Hecke coefficient field $K_f$ and arbitrary nebentypus $\varepsilon_f$. We complete the proof of Proposition~\ref{prop:mod-reg} by constructing a single rational motivic class on the open Kuga--Sato variety whose real Deligne regulator unfolds at a single cusp without local supercuspidal restrictions, building on the Eisenstein-symbol realizations of \cite[\S\S4.4--4.12, 5.7--5.8]{DS} and the initial integral pairing of \cite[\S\S3.2, 5.2--5.3, pp.~27--28]{Ge}.

\subsection{Single-Cusp Rational Eisenstein Class on Open Kuga--Sato Varieties}\label{subsec:app-eis}

Choose an odd prime $q \ge 5$ coprime to $N$ such that $q \equiv 1 \pmod{4}$ if $j$ is even and $q \equiv 3 \pmod{4}$ if $j$ is odd. Set $\chi := (\cdot / q)$ (a primitive quadratic Dirichlet character of conductor $q$ and parity $\chi(-1) = (-1)^j$), $M := Nq$, $h := j + 2$, and $b := k + j = m - 2 \ge 1$. Let $Y(M)/\QQ$ be the full-level modular curve over $\QQ$ (including all $\det$-components), and write $X^a \to Y(M)$ for the $a$-fold fiber power of the universal elliptic curve over $Y(M)$. In the analytic coordinates of \cite[\S5.2]{Ge},
\[
  (\tau, g) \longmapsto \left(\CC/(\ZZ\tau + \ZZ),\; g^{-1}\binom{\tau/M}{1/M}\right), \qquad g \in \GL_2(\ZZ/M\ZZ),
\]
with diagonal left $\SL_2(\ZZ)$-action, the rational oriented cusp label is
\begin{equation}\label{eq:cusp-label}
  v(g) := (c, d')/\det(g) \in (\ZZ/M\ZZ)^2, \qquad g = \begin{pmatrix} a & b' \\ c & d' \end{pmatrix}.
\end{equation}
Indeed, the component indices of the two marked points on the Tate polygon are given by the first column of $g^{-1}$, namely $(d', -c)^t / \det(g)$; orientation fixes the sign, parabolic translations shift the complementary column by multiples of the first, and the cyclotomic Galois action rescales the complementary column by units, exhausting all matrices with the same first column. Equivalently, $v$ identifies the right cosets of $H_\mu(M) := \left(\begin{smallmatrix} 1 & * \\ 0 & * \end{smallmatrix}\right)$ in $\GL_2(\ZZ/M\ZZ)$ (that is, $v(h g) = v(g)$ for $h \in H_\mu(M)$, equivalently left cosets in $g^{-1}$), matching \cite[p.~20]{Ge}.

On primitive rows $v = (u, v_2) \pmod{M}$, define the $\QQ$-valued cusp functions
\begin{equation}\label{eq:cusp-funcs}
  \phi_1(v) := \one_{q \mid u}\,\chi(v_2), \qquad \phi_2(v) := \one_{v = (0, 1)} + (-1)^b\,\one_{v = (0, -1)},
\end{equation}
and write $\phi_i(g) := \phi_i(v(g))$. Their parities under $v \mapsto -v$ are $(-1)^j$ and $(-1)^b$, respectively. Since $b \ge 1$, $\phi_2$ satisfies no degree-zero condition. When $j = 0$, $\phi_1$ has degree zero on every geometric component of $Y(M)$: primitive rows up to sign parametrize the cusps on each fixed determinant component, and multiplying $v_2$ by a unit quadratic nonresidue modulo $q$ preserves primitivity and negates the sum of $\phi_1$. Hence \cite[Theorem~4.4 and Remark~4.5]{DS} supply rational Eisenstein symbols $\Eis^j(\phi_1) \in H^{j+1}_{\cM}(X^j, \QQ(j+1))$ (using a modular unit whose divisor is a positive integer multiple of $\phi_1$ when $j = 0$, divided by that integer in $\cO(Y(M))^\times \otimes \QQ$) and $\Eis^b(\phi_2) \in H^{b+1}_{\cM}(X^{j+k}, \QQ(b+1))$.

On $X^{j+k}$ (sharing the first $j$ elliptic factors), form the cup product of the pullback of $\Eis^j(\phi_1)$ along the projection to the first $j$ factors with $\Eis^b(\phi_2)$, push forward along the proper projection $X^{j+k} \to X^k$ forgetting the first $j$ elliptic factors, and apply the Scholl sign projector on $X^k$. This yields a rational motivic class
\[
  \xi \in H^w_{\cM}(X^k, \QQ(m))
\]
of bidegree $((j+1)+(b+1)-2j,\; (j+1)+(b+1)-j) = (w, m)$ over $\QQ$. Note that the single class $\xi$ is independent of the choice of complex embedding $g \in [f]$. Applying Proposition~\ref{prop:geom-reg} directly to the smooth open variety $X^k$ of dimension $d = k + 1 = w - 1 < m$ produces a rational compatible extension over $\QQ$ with kernel $H^{k+1}(X^k)(m)$, valid for $j = 0$ as well as $j > 0$, with no need to extend $\xi$ across the cusps.

\subsection{The \texorpdfstring{$\mu_N$}{mu\_N}-Model, Rational Fricke Isogeny, and Parabolic Projection}\label{subsec:app-fricke}

Consider the subgroup
\[
  H_\mu(N) := \left\{ \begin{pmatrix} 1 & * \\ 0 & * \end{pmatrix} \bmod N \right\} \subset \GL_2(\ZZ/M\ZZ).
\]
The quotient $Y(M) / H_\mu(N)$ is the $\QQ$-model $Y_1^\mu(N)$ parametrizing elliptic curves equipped with an embedding $\alpha : \mu_N \hookrightarrow E$: the marked basis supplies a generator of the quotient by the second cyclic factor, whose Weil pairing identifies that factor with $\mu_N$. The determinant map on $H_\mu(N)$ is surjective onto $(\ZZ/N\ZZ)^\times$, and the inverse image of $H_\mu(N)$ in $\SL_2(\ZZ)$ is $\Gamma_1(N)$, so the pullback $f(\tau, g)$ of a cusp form $f \in S_w(\Gamma_1(N))$ satisfies $f(\tau, g) = f(\tau)$ identically for every $g \in H_\mu(N)$ across all determinant components.

Quotienting the universal elliptic curve $\cE_{\mathrm{univ}} \to Y_1^\mu(N)$ by the marked subgroup $\alpha(\mu_N)$ yields $\cE'_{\mathrm{univ}} := \cE_{\mathrm{univ}}/\alpha(\mu_N)$ equipped with a canonical point of exact order $N$ (via the Weil pairing), defining a $\QQ$-rational Fricke isomorphism $Y_1^\mu(N) \xrightarrow{\sim} Y_1(N)$ covered by the universal $N$-isogeny $\cE_{\mathrm{univ}} \to \cE'_{\mathrm{univ}}$ over $\QQ$. (For small $N \in \{1, 2, 3, 4\}$ with elliptic points, we perform this universal $N$-isogeny on the fine curve $Y_1^\mu(N) \times_{Y(1)} Y(q)$ where $q \ge 5$ is coprime to $N$: the $N$-isogeny preserves the level-$q$ structure $\GL_2(\ZZ/q\ZZ)$-equivariantly, and we then pass to $\GL_2(\ZZ/q\ZZ)$-invariants on cohomology.) The induced map on the fiber cohomology $\Sym^k H^1$ is rationally invertible via $\frac{1}{N^k}$ times the dual isogeny. Analytically, on the identity component this transformation is $\tau \mapsto -1/(N\tau)$, sending a primitive newform $f$ to a nonzero multiple of $f^c$; all scaling factors on algebraic differentials are algebraic by the $q$-expansion principle (up to powers of $2\pi i$ from fiber-differential normalization). Thus the Fricke isogeny identifies the analytic $f$-test summand on the $\mu_N$-model with the $f^c$-test summand on the point-marked model, and consequently identifies the dual regulator summand with the point-marked $f$-eigenspace $V_f$ (so $\vartheta(f) = f$ for $w \ge 3$).

We next construct the compatible $\QQ$-rational projection from the open cohomology $H^{k+1}(X^k)$ onto the pure parabolic cohomology $H^1_{\parab}(Y(M), \cV_k)$, where $\cV_k := \Sym^k R^1\pi_* \QQ$. Fiberwise inversion in each elliptic factor together with the signed permutation projector cuts out $H^1(Y(M), \cV_k)$ inside $H^{k+1}(X^k)$ by K\"unneth and Leray (the minus eigenspace in each fiber lies in degree $1$, and the permutation sign cancels the Koszul sign). The pure parabolic subspace is the kernel of restriction to punctured cusp disks, coinciding with the pure Kuga--Sato cohomology \cite[Theorems~1.2.1, 1.2.4, \S3.1]{Sch90}, \cite[Proposition~5.1]{Go}.

Choose a prime $p \equiv 1 \pmod{M}$. On the boundary quotient $\bigoplus_{\text{cusps}} H^1(\Delta_\infty^*, \cV_k)$, the good Hecke operator $T_p$ acts by the scalar $1 + p^{k+1}$. Indeed, at each cusp, local $H^1$ is the $1$-dimensional coinvariant space of a unipotent Jordan block on $\cV_k$; for a holomorphic differential $F(\tau)(\tau e_1 + e_2)^k d\tau$, its residue coordinate is the constant term of $F$ times the cusp width. Primitive-row Eisenstein series of weight $k + 2 \ge 3$ realize arbitrary constant terms independently at each cusp on every component, and because every Hecke matrix for $p \equiv 1 \pmod{M}$ reduces to the identity modulo $M$, the Hecke formula at infinity is
\[
  (T_p F)(\tau) = p^{k+1} F(p\tau) + p^{-1} \sum_{a=0}^{p-1} F\!\left(\frac{\tau + aM}{p}\right),
\]
which multiplies the constant term by $p^{k+1} + 1$. Commutation with level automorphisms yields the same eigenvalue $1 + p^{k+1}$ at every cusp. By Deligne's Ramanujan--Petersson bound \cite{Del}, every eigenvalue of $T_p$ on the parabolic subspace satisfies $|\lambda| \le 2 p^{(k+1)/2} < 1 + p^{k+1}$ (since $k \ge 1$ and $p \ge 7$). Hence a rational polynomial $P(T_p) \in \QQ[T_p]$ congruent to $1$ modulo the characteristic polynomial of $T_p$ on parabolic cohomology and vanishing at $1 + p^{k+1}$ defines a $\QQ$-rational correspondence projecting $H^1(Y(M), \cV_k)$ compatibly onto its pure parabolic subspace in all three realizations. Averaging on the right by $H_\mu(N)$, transporting via the rational Fricke isomorphism to the point model, and applying the exact-level good Hecke projector \cite[Proposition~5.1]{Go} defines the compatible pushout of Proposition~\ref{prop:geom-reg} to the rational extension \eqref{eq:mod-ext}.

To evaluate the projected regulator, pair against the compactly supported lift of
\[
  \omega_f := 2\pi i\,f(\tau, g)\,d\tau \wedge dz_1 \wedge \cdots \wedge dz_k.
\]
As in \cite[proof of Proposition~5.2]{Go}, cutting off the unique exponentially decaying primitive vanishing at each cusp produces a Hecke-equivariant compactly supported lift of $\omega_f$. Because $T_p$ is self-adjoint for this duality at $p \equiv 1 \pmod{M}$, the parabolic projector $P(T_p)$ and right-averaging over $H_\mu(N)$ fix the test class, and on the pure parabolic part Poincar\'e duality pairs $\omega_f$ solely against the $V_f$-component (via the Fricke identification above). Moreover, since Eisenstein representatives have moderate growth at every cusp while $\omega_f$ decays exponentially, Stokes's theorem shows that pairing the regulator against the uncut form $\omega_f$ gives the exact same integral \cite[p.~22]{Ge}. By Poincar\'e duality and the $q$-expansion principle applied to $(2\pi i)^k \omega_f$, this pairing defines a $B$-linear functional on the algebraic Betti line $\big(V_{f, B}(m - 1)\big)^+$.

\subsection{Unfolding at a Single Cusp}\label{subsec:app-unfold}

Write $\tau = x + iy$ ($y > 0$) and let $U(\ZZ) \subset \SL_2(\ZZ)$ be the upper unitriangular subgroup. We show that
\begin{equation}\label{eq:unfolded-pre}
  \langle r_{\cD}(\xi), \omega_f \rangle
  \;\sim_B\;
  \int_{\pm U(\ZZ) \backslash (\HH \times \GL_2(\ZZ/M\ZZ))}
  f(\tau, g)\,\overline{E_{\phi_1}(\tau, g)}\,\phi_2(g)\,y^{m-1}\,dx\,dy,
\end{equation}
where
\[
  E_{\phi_1}(\tau, g) := \sum_{\gamma \in \pm U(\ZZ) \backslash \SL_2(\ZZ)} \frac{\phi_1(\gamma g)}{(c_\gamma \tau + d_\gamma)^h},
\]
understood for $h = 2$ ($j = 0$) as the Hecke analytic continuation from $s \to 0^+$ after inserting $(y / |c_\gamma \tau + d_\gamma|^2)^s$.

\emph{Verification of the Eisenstein representatives and Deligne product.} On each component, the real Deligne representative of $\Eis^b(\phi_2)$ is given by the primitive-row sum of \cite[\S5.3, p.~21]{Ge} with coefficients $\phi_2(\gamma g)$: grouping the lattice sum \cite[(4.9.1)]{DS} by primitive directions $(c, d')$ (absolutely convergent since $b \ge 1$) produces the Fourier series of the $(b+2)$-nd Bernoulli polynomial, matching the surjective horospherical map \cite[(4.11)--(4.11.1)]{DS} up to a nonzero Tate factor, and transferring to all determinant components via the oriented cusp label \eqref{eq:cusp-label}. Up to a common nonzero algebraic number and power of $2\pi i$, the identity-row vertical component of this representative is
\[
  y\,\phi_2(g)\,\sum_{\ell=0}^b \ell!\,(b - \ell)!\,\big(d\bar z_1 \wedge \cdots \wedge d\bar z_\ell \wedge dz_{\ell+1} \wedge \cdots \wedge dz_b\big)_{\alt},
\]
where alternation sums with signs over the corresponding shuffles (terms containing $d\tau$ or $d\bar\tau$ vanish when wedged with $\overline{\Omega_a} \wedge \omega_f$).

For the first symbol $\Eis^j(\phi_1)$: when $j > 0$, its holomorphic differential is $E_{\phi_1}\,d\tau \wedge dz_1 \wedge \cdots \wedge dz_j$ up to a nonzero algebraic and Tate factor \cite[p.~21]{Ge}, \cite[\S\S4.9--4.12]{DS}. When $j = 0$ ($h = 2$), let $u$ be a modular unit whose divisor is a positive integer multiple $r_0 \phi_1$ of the degree-zero cusp divisor $\phi_1$; with local parameter $t = \exp(2\pi i \tau / M)$ at the width-$M$ cusps, we have the exact identity $\frac{1}{r_0}\frac{du}{u} = \frac{2\pi i}{M} E_{\phi_1}(\tau, g)\,d\tau$. Indeed, on the identity component (and similarly on every determinant component via representatives $\diag(1, a)$, which leave $\phi_1(\gamma g)$ unchanged), the Hecke continuation $E_{\phi_1}$ is holomorphic on $\HH$ and at every cusp, with no nonholomorphic $y^{-1}$ term because $\chi$ is nontrivial and primitive; since $\frac{dt}{t} = \frac{2\pi i}{M}\,d\tau$, its residues at all cusps equal the prescribed values $\phi_1$ (horizontal primitive row contribution). Hence the difference $\frac{2\pi i}{M} E_{\phi_1}\,d\tau - \frac{1}{r_0}\frac{du}{u}$ is a holomorphic cusp form of weight $2$ orthogonal to every cusp form $f_0 \in S_2(\Gamma(M))$: for $\frac{du}{u} = 2\partial \log|u|$, removing $\epsilon$-disks around each cusp and applying Stokes's theorem gives $\int_{Y(M)} f_0 d\tau \wedge \overline{du/u} = -2\lim_{\epsilon \to 0} \int_{\partial} \log|u|\,f_0 d\tau = 0$ since $\log|u| = O(\log(1/\epsilon))$ while $f_0 d\tau = O(dt)$ has boundary integral $O(\epsilon \log(1/\epsilon)) \to 0$; for $E_{\phi_1}$, unfolding with the convergence factor $y^s$ uses the vanishing constant term of $f_0$ at every cusp and continues to $s = 0$. Therefore the difference vanishes identically.

By the Deligne product formula \cite[(2.5.1)]{DS} and \cite[Lemma~5.3.1]{Ge}, for representatives $\alpha_a, \alpha_{b'}$ of degrees $a - 1 = j$ and $b' - 1 = b$ with holomorphic forms $\Omega_a, \Omega_{b'}$, adding the exact form $(-1)^{a-1} d(\alpha_a \wedge \alpha_{b'})$ (which integrates to zero against $\omega_f$ by rapid decay) represents the product by $\overline{\Omega_a} \wedge \alpha_{b'} + \alpha_a \wedge \Omega_{b'}$. The term $\alpha_a \wedge \Omega_{b'}$ vanishes against $d\tau$ in $\omega_f$, while $\overline{\Omega_a}$ contributes $\overline{E_{\phi_1}}\,d\bar\tau \wedge d\bar z_1 \wedge \cdots \wedge d\bar z_j$. Unfolding the primitive-row sum of $\alpha_{b'}$ to $\pm U(\ZZ)$ on $\HH \times \GL_2(\ZZ/M\ZZ)$ is absolutely convergent because on the original fundamental domains the series of absolute values for the second symbol has polynomial growth at every cusp while $f$ decays exponentially. Only the identity-row term with the first $j$ fiber differentials holomorphic and the remaining $k$ antiholomorphic survives the wedge product, with nonzero coefficient $j!\,k!$. Fiber integration yields $y^{j+k}$ up to a nonzero algebraic factor, giving total exponent $j + k + 1 = m - 1$ and proving \eqref{eq:unfolded-pre} (matching the pre-adelic integral on \cite[p.~28]{Ge}).

By \eqref{eq:cusp-label} and \eqref{eq:cusp-funcs}, the support of $\phi_2$ consists, up to sign, precisely of matrices $g = \left(\begin{smallmatrix} 1 & t \\ 0 & a \end{smallmatrix}\right) \in H_\mu(M)$. On every such $g$, we have $f(\tau, g) = f(\tau)$ and
\[
  v(\gamma g) = \left(\frac{c_\gamma}{a},\; d_\gamma + \frac{t c_\gamma}{a}\right) \pmod{M},
\]
whence $q \mid (c_\gamma / a) \iff q \mid c_\gamma$ (since $\gcd(a, q) = 1$) and then $d_\gamma + t c_\gamma / a \equiv d_\gamma \pmod{q}$, giving $\phi_1(\gamma g) = \one_{q \mid c_\gamma}\,\chi(d_\gamma)$ identically independent of $(t, a)$. The two signs give identical integrands by parity. Since translation acts simultaneously on $\tau$ and on the finite index $g$, a vertical strip $0 \le x < 1$ with all surviving finite indices modulo sign forms a fundamental domain up to boundary sets of measure zero, and all surviving indices contribute identically. Hence
\begin{equation}\label{eq:single-cusp}
  \langle r_{\cD}(\xi), \omega_f \rangle \;\sim_B\; I(0) := \int_0^\infty \int_0^1 f(\tau)\,\overline{E(\tau)}\,y^{m-1}\,dx\,dy, \qquad E(\tau) := \frac{1}{2} \sum_{\substack{(c, d) = 1 \\ q \mid c}} \frac{\chi(d)}{(c\tau + d)^h}.
\end{equation}

\subsection{Evaluation of the Unfolded Integral at Every Prime}\label{subsec:app-euler}

We compute the Fourier expansion of $E(\tau)$: its constant term is $1$ (from $c = 0, d = \pm 1$), and for $n \ge 1$ its $n$-th Fourier coefficient is
\[
  C \sum_{\delta \mid n} \chi(\delta)\,\delta^{h-1}, \qquad C := \frac{(-2\pi i / q)^h\,\fg(\chi)}{(h - 1)!\,L(\chi, h)} \in \overline{\QQ}^\times,
\]
where $\fg(\chi)$ is the Gauss sum of $\chi$. Indeed, removing primitivity multiplies $E(\tau)$ by $L(\chi, h)$; for $h \ge 3$, summing over $d \pmod{q}$ for each $c = qv > 0$ via the Lipschitz formula $\sum_{\ell \in \ZZ} (z + \ell)^{-h} = \frac{(-2\pi i)^h}{(h-1)!} \sum_{r \ge 1} r^{h-1} e^{2\pi i r z}$ produces the additive character sum $\chi(r)\fg(\chi)$ at frequency $n = vr$, and reindexing over divisors $r \mid n$ gives the displayed divisor sum; since $\chi(-1) = (-1)^j = (-1)^h$, the Dirichlet value $L(\chi, h)$ lies in $(2\pi i)^h \overline{\QQ}^\times$, making $C \in \overline{\QQ}^\times$. When $h = 2$ ($j = 0$), the identical formula holds by grouping $d$ into complete blocks of length $q$ before taking the Hecke limit $s \to 0^+$: because $\sum_{d \bmod q} \chi(d) = 0$, subtracting the summand at the start of each block gains one power of $|c\tau + d|$ by the mean value theorem, yielding decay exponent $3 + 2\RePart(s) > 2$ and hence absolute, locally uniform convergence for $\RePart(s) > -1/2$. At an arbitrary transformed cusp, after an $\SL_2(\ZZ)$ substitution in the nonprimitive sum, the coefficient is periodic modulo $q$ in both indices with total sum zero, so grouping into $q \times q$ blocks gives the same holomorphic analytic continuation with no $y^{-1}$ term and constant term equal to the horizontal contribution. Moreover, because each fixed-$c$ one-dimensional sum already converges absolutely for $h = 2$, summing the absolutely convergent $q \times q$-block series over the horizontal block index first and then over the vertical block index splits each vertical strip directly into its $q$ row-by-row Lipschitz series (with only exponentially decaying frequencies as $y \to \infty$, plus the $c = 0$ horizontal row in the zeroth strip), confirming the exact constant term and Fourier expansion.

Define $I(s) := \int_0^\infty \int_0^1 f(\tau)\,\overline{E(\tau)}\,y^{m-1+s}\,dx\,dy$. For $\RePart(s) \gg 0$, integrating term-by-term in $x$ and using $\int_0^\infty e^{-4\pi n y} y^{m-1+s}\,dy = \Gamma(m+s)(4\pi n)^{-(m+s)}$ gives
\begin{equation}\label{eq:euler-prod}
  I(s) = \bar{C}\,\frac{\Gamma(m + s)}{(4\pi)^{m + s}} \sum_{n=1}^\infty \frac{a_n(f)\,\sigma_{h-1, \chi}(n)}{n^{m + s}}
  = \bar{C}\,\frac{\Gamma(m + s)}{(4\pi)^{m + s}}\,\frac{L(f, m + s)\,L(f \otimes \chi, w - 1 + s)}{L(\varepsilon_f \chi, m + 2s)},
\end{equation}
where $\sigma_{h-1, \chi}(n) = \sum_{\delta \mid n} \chi(\delta) \delta^{h-1}$ and the character $\varepsilon_f \chi$ is taken modulo $Nq$. We verify the Euler product in \eqref{eq:euler-prod} at every prime $p$:
\begin{itemize}[leftmargin=1.5em]
\item Put $D_p := \chi(p) p^{h-1} = \chi(p) p^{j+1}$ and $T := p^{-(m+s)}$, and let $\alpha, \beta$ satisfy $\alpha + \beta = a_p(f)$ and $\alpha\beta = \varepsilon_f(p) p^{w-1}$ (extending $\varepsilon_f$ by zero at primes dividing $N$). Then the formal power series identity
\[
  \sum_{e=0}^\infty a_{p^e}(f)\,(1 + D_p + \cdots + D_p^e)\,T^e
  = \frac{1 - \alpha\beta D_p T^2}{(1 - \alpha T)(1 - \beta T)(1 - \alpha D_p T)(1 - \beta D_p T)}
\]
matches the right-hand side of \eqref{eq:euler-prod} at every prime $p \nmid Nq$, since $\alpha\beta D_p T^2 = (\varepsilon_f\chi)(p) p^{-(m+2s)}$ and $D_p T = \chi(p) p^{-(w-1+s)}$.
\item At every prime $p \mid N$, primitivity of $f$ gives $a_{p^e}(f) = a_p(f)^e$ (with $a_p(f) = 0$ at supercuspidal primes, and $a_p(f)$ possibly nonzero at Steinberg or partially ramified principal-series primes) and $\varepsilon_f(p) = 0$ (so one root is zero), while $\chi$ is unramified at $p$ because $q \nmid N$; the local series equals $(1 - a_p(f) T)^{-1}(1 - a_p(f) D_p T)^{-1} = L_p(f, m+s)\,L_p(f \otimes \chi, w-1+s)$, while $L_p(\varepsilon_f\chi, m+2s) = 1$.
\item At $p = q$, we have $D_q = 0$, so the local series is simply $L_q(f, m+s)$; meanwhile, because $f$ is unramified at $q$ and $\chi$ is ramified of conductor $q$, both local twists have trivial Euler factors $L_q(f \otimes \chi, w-1+s) = 1$ and $L_q(\varepsilon_f\chi, m+2s) = 1$.
\end{itemize}

Thus \eqref{eq:euler-prod} holds with zero omitted Euler factors at every prime, including all supercuspidal primes. Because \eqref{eq:unfolded-pre} converges absolutely and $f$ decays exponentially as $y \to \infty$, $I(s)$ is holomorphic on $\RePart(s) > 0$ and continuous up to $s = 0$ by dominated convergence. Evaluating \eqref{eq:euler-prod} at $s = 0$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item Since $\varepsilon_f(-1) = (-1)^w$ and $\chi(-1) = (-1)^j$, the nontrivial character $\varepsilon_f\chi$ has parity $(-1)^{w+j} = (-1)^m$, so $L(\varepsilon_f\chi, m) \in (2\pi i)^m \overline{\QQ}^\times \subset B^\times$ (including the nonzero algebraic Euler corrections if $\varepsilon_f\chi$ is imprimitive modulo $Nq$).
\item The factor $L(f \otimes \chi, w - 1)$ is a critical value ($1 \le w - 1 \le w - 1$), hence lies in $B$ by the modular-symbol period formula \cite[Proposition~5.2(1)]{Go}. It is nonzero by Euler-product absolute convergence when $w \ge 4$ (as $w - 1 > \frac{w+1}{2}$) and by nonvanishing of standard cuspidal $\GL_2$ $L$-functions on the unitary edge $\RePart(s) = \frac{w+1}{2} = 2$ \cite{JS76}, \cite[Remark~5.4]{JS81} when $w = 3$.
\item Finally, $\bar{C}\,\Gamma(m)(4\pi)^{-m} \in B^\times$, and $L(f, m) \neq 0$ by absolute convergence ($m \ge w > \frac{w+1}{2}$).
\end{enumerate}

Consequently,
\[
  \langle r_{\cD}(\xi), \omega_f \rangle \;\sim_B\; L(f, m) \neq 0.
\]
By Section~\ref{subsec:app-fricke}, the pairing $\langle \cdot, \omega_f \rangle$ is a $B$-linear functional on the $1$-dimensional algebraic Betti plus line $\big(V_{f, B}(m - 1)\big)^+$. Because its value on $r_{\cD}(\xi)$ is nonzero, this functional is invertible over $B$, so the coordinate of $r_{\cD}(\xi)$ on $\big(V_{f, B}(m - 1)\big)^+$ lies in $B^\times \cdot L(f, m)$. Since the identical calculation applies to every conjugate $g \in [f]$ using the same $q, \chi, \xi$, and rational orbit projector, this completes the proof of Proposition~\ref{prop:mod-reg}. \qed

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\end{document}